\documentclass[11pt]{amsart}
\pdfoutput=1

\usepackage[usenames,dvipsnames]{xcolor}   %

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}

\usepackage[letterpaper,margin=1in]{geometry}

\usepackage{lmodern}
\usepackage{microtype}
\usepackage{etoolbox}                 %
\usepackage{lettrine}

\usepackage{mathtools}
\usepackage{amsmath,amssymb,amsfonts,amsxtra,bm}
\usepackage{amsthm}
\usepackage{mathrsfs}
\usepackage{latexsym}
\usepackage{nicefrac}       %

\usepackage{booktabs}
\usepackage{makecell,multirow}       %
\usepackage{colortbl}
\usepackage{graphicx}
\usepackage{epstopdf}
\usepackage{float}
\floatstyle{plaintop}
\restylefloat{table}
\usepackage{footnote, tablefootnote}

\usepackage{enumitem}
\usepackage{algorithm}
\usepackage{algorithmic}
\usepackage{comment}
\usepackage{xspace}
\usepackage{url}
\usepackage[most]{tcolorbox}

\usepackage[round]{natbib}

\usepackage{hyperref}

\numberwithin{equation}{section}

\makeatletter

\definecolor{darkblue}{rgb}{0.0,0.0,0.65}
\definecolor{darkred}{rgb}{0.68,0.05,0.0}
\definecolor{darkgreen}{rgb}{0.0,0.29,0.29}
\definecolor{darkpurple}{rgb}{0.47,0.09,0.29}

\patchcmd{\section}{\scshape}{\fontfamily{ppl}\bfseries\scshape\selectfont}{}{%
  \PackageWarning{aiproofs}{Could not bold the section font; amsart may have changed}}

\newcommand{\aiauthor}{%
  \author[Suvrit Sra]{Suvrit Sra\textsuperscript{\normalfont*}}%
  \thanks{*\,TU Munich, Dept.~of Mathematics, School of CIT; Garching, Germany.
    Email: \texttt{s.sra@tum.de}.}}

\newcommand{\preprintslink}[2]{%
  \thanks{First public release: #2, as v1 in the author's preprint repository,
    \url{https://github.com/suvrit/preprints/tree/main/preprints/#1}; every
    version is kept there with its timestamp.}}
\newcommand{\arxivlink}[1]{%
  \thanks{Also on arXiv: \url{https://arxiv.org/abs/#1}.}}
\newcommand{\preprintsfooter}[2]{%
  \def\ps@firstpage{\ps@plain
    \def\@oddfoot{\hfil\parbox[t]{\textwidth}{\centering\normalfont\scriptsize
      First public release: #2, as v1 in the author's preprint repository,
      \url{https://github.com/suvrit/preprints/tree/main/preprints/#1};
      every version is kept there with its timestamp.\\[3pt]\thepage}\hfil
      \global\topskip\normaltopskip}%
    \let\@evenfoot\@oddfoot
    \def\@oddhead{\@serieslogo\hss}%
    \let\@evenhead\@oddhead}}

\makeatother

\hypersetup{colorlinks=true,linkcolor=red!60!black,citecolor=green!48!black,urlcolor=blue!60!black}
\setlist{nosep,leftmargin=*}

\newcommand{\contriblabel}[1]{{\color{darkblue}\bfseries(#1)}}
\newlist{contributions}{enumerate}{1}
\setlist[contributions]{label=\contriblabel{\arabic*},ref=(\arabic*),
  leftmargin=2.4em,labelsep=0.5em,itemsep=1pt,topsep=2pt}

\newenvironment{aiusage}{\section*{AI usage}}{}

\newcommand{\aiacknowledgements}[1][]{%
  \section*{Acknowledgements}
  \if\relax\detokenize{#1}\relax\else #1\ \fi
  The author (SS) thanks the Alexander von Humboldt (AvH) Foundation for
  their generous support via a Humboldt Professorship in AI.%
}

\newcommand{\reals}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}

\newcommand{\nlsum}{\sum\nolimits}
\newcommand{\nlprod}{\prod\nolimits}

\DeclareMathOperator{\Vol}{Vol}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\definecolor{cdarkred}{RGB}{180,70,30} %
\definecolor{cdarkgreen}{RGB}{0,130,0} %
\definecolor{azure}{RGB}{240,255,255}
\definecolor{cmidgreen}{RGB}{201,219,216}
\definecolor{clightgreen}{RGB}{200,255,200}
\definecolor{clightgray}{RGB}{240,240,240}
\definecolor{cmygreen}{RGB}{10,120,0}
\definecolor{cmyblue}{RGB}{50,50,255}
\definecolor{sblue}{RGB}{100,100,255}
\definecolor{cmypurple}{RGB}{150,50,180}
\definecolor{cmyred}{RGB}{238, 64,  0}
\definecolor{cdarkblue}{RGB}{30,75,170}
\definecolor{csharpred}{RGB}{255,0,0}

\tcbset{dashedrounded/.style={no borderline,borderline={0.5pt}{0pt}{dashed},arc=4pt}}
\tcbset{supporting/.style={colback=gray!8!white}}
\newtcolorbox{dashedbox}[1][]{
  before={\par\medskip\noindent},
  after={\par\medskip},
  colback=yellow!6!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=2pt,
  left=2pt,
  right=2pt,
  bottom=0pt,
  dashedrounded,
  #1
}

\newtcbox{\tcbmathbox}[1][]{
  nobeforeafter,
  colback=yellow!30!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=0pt,
  left=1pt,
  right=1pt,
  bottom=0pt,
  borderline horizontal={0.5pt}{0pt}{dashed},
  borderline vertical={0.5pt}{0pt}{dashed},
  #1
}

\hypersetup{pdftitle={Toward the Kneser--Poulsen conjecture for intersections of congruent balls},pdfauthor={Suvrit Sra}}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\dd}{\,\mathrm d}


\begin{document}
\title[Toward the Kneser--Poulsen conjecture for intersections of balls]{Toward the Kneser--Poulsen conjecture\\ for intersections of congruent balls}
\aiauthor
\date{December 15, 2026}

\begin{abstract}
The Kneser--Poulsen conjecture for intersections asserts that a contraction of the centers of congruent balls does not decrease the volume of their intersection. We prove this conjecture assuming each distance between two centers strictly contracts by a factor at most $0.9855$ of its initial value. The factor $0.9925$ suffices in three dimensions, and $1-1/(14\sqrt d)$ in all sufficiently large dimensions $d$. The proofs combine the lifting method of Bezdek and Connelly with differential inequalities for the volume of the intersection as a function of the radius, and they are computer-assisted.
\end{abstract}

\preprintslink{kp1}{19 December 2026}
\maketitle
\addtocontents{toc}{\protect\setcounter{tocdepth}{-1}}

\section{Introduction}\label{sec:intro}
When the centers of a family of congruent balls move so that no pair ends up farther apart, the balls overlap more, and one expects their union to shrink and their intersection to expand. \citet{poulsen1954} and \citet{kneser1955} conjectured the first statement, while \citet[Conjecture~2]{bezdekconnelly2002} stated the second. Let $Y=(y_1,\ldots,y_N)$ be points in $\reals^d$; we say $Y$ is a \emph{contraction} of $X=(x_1,\ldots,x_N)$ if $\|y_i-y_j\|\le\|x_i-x_j\|$ for all $i<j$. The conjecture for intersections is
\begin{equation}\label{eq:kp}
 \Vol(K_X(r))\le\Vol(K_Y(r))\quad(r>0),\qquad\text{where}\quad K_X(r)=\bigcap_{i=1}^N\overline B(x_i,r)
\end{equation}
is the intersection of the closed balls of radius $r$ about the points of $X$. Both conjectures are open in every dimension $d\ge3$. This paper is a step toward the intersection inequality~\eqref{eq:kp}.

Inequality~\eqref{eq:kp} is known in several cases. It follows from the variation formula of \citet{csikos1998} when $Y$ is reached from $X$ by a continuous motion of the centers along which no distance increases. Such a motion need not exist in $\reals^d$, but it always exists in $\reals^{2d}$, and \citet{bezdekconnelly2002} used this fact to prove~\eqref{eq:kp} in the plane for any number of disks. In higher dimensions, \eqref{eq:kp} has been proved only under restrictions on the number of balls, the form of the contraction, or the radius. The inequality holds for $N\le d+1$ balls by \citet{gromov1987}, for $N\le d+3$ by Bezdek and Connelly, for $N\le d+4$ by \citet{wupeng2026}, and for $N\le d+5$ by \citet{abpr2026}. It holds for \emph{uniform} contractions, in which every distance of $Y$ is at most every distance of $X$, by \citet{bezdeknaszodi2018} for sufficiently many balls and by \citet[Theorem~1.2]{abpr2026} for any number. And \citet{gorbovickis2013} proved it for every contraction at all radii beyond a threshold determined by $X$ and $Y$. For $N\ge d+6$ balls the general case remains open.

We restrict only the strength of the contraction. We call $Y$ an \emph{$s$-contraction} of $X$ if
\[
 \|y_i-y_j\|\le s\,\|x_i-x_j\|\qquad(i<j),
\]
so that the map $x_i\mapsto y_i$ has Lipschitz constant at most $s$, and a \emph{strict contraction} is an $s$-contraction whose factor $s<1$ is fixed in advance. Our main theorem states that~\eqref{eq:kp} holds for every $s$-contraction with $s=0.9855$. %
If we could prove~\eqref{eq:kp} whenever every distance shrinks strictly, but without needing a fixed $s$, we would prove the full conjecture. %
A strict contraction with a fixed $s$ is easier to handle because it comes with a margin. If $Y$ is an $s$-contraction of $X$, then it is a (usual) contraction of $sX$, whose intersection is larger than that of $X$ by a definite amount. To prove the conjecture we would have to show that the passage from $sX$ to $Y$ loses no volume, whereas for our theorem it is enough to show that it loses less than the margin. The method of Bezdek and Connelly gives~\eqref{eq:kp} on average over the radius, and we pay for the averaging with the margin.

\subsection{Main contributions} We say that a factor $s$ \emph{suffices in dimension $d$} if~\eqref{eq:kp} holds for every $s$-contraction of configurations in $\reals^d$, whatever the number of points.

\vskip4pt
\noindent\textbf{\emph{Our main results}} are the following.
\begin{enumerate}[leftmargin=2.8em,labelsep=0.5em]
\item[\contriblabel{1}] \emph{Strict contractions.} We prove that the factor $1971/2000=0.9855$ suffices in every dimension (Theorem~\ref{thm:factor}). The factor improves to $397/400=0.9925$ in dimension three and to $1-1/(14\sqrt d)$ in every sufficiently large dimension, so the shrinkage we require tends to zero as the dimension grows. %
\item[\contriblabel{2}] \emph{Arbitrary contractions.} For an arbitrary contraction we bound the loss instead. We prove that every contraction of at most $d+6$ balls keeps at least the fraction $\sqrt{6/(\pi e)}\approx0.838$ of the volume of the intersection (Theorem~\ref{thm:relative}), so at the smallest number of balls for which~\eqref{eq:kp} is open a contraction loses less than $16.2$ percent of the intersection, in every dimension. Measured against one ball, the loss in three dimensions is less than half a percent of the volume of the ball, for any number of balls (Proposition~\ref{prop:lens-bound}).
\end{enumerate}

\vskip8pt
\noindent\textbf{\emph{Supplementary results}.} For few balls the factor moves closer to one, and for $d+6$ balls it suffices that every distance shrinks by the proportion $30\log(d+6)/d^2$ (Theorem~S2.6). If some contraction loses volume, then a pair that maximizes the loss with the fewest balls satisfies first- and second-order conditions, and with these conditions we describe what a counterexample would have to look like (Theorem~S4.1). The supplement also contains an equality theorem, an approximation of the loss for many balls by configurations of few balls, and a semidefinite test of~\eqref{eq:kp} for an individual contraction (Theorems~S4.3 and~S5.1, Section~S6).

\section{The lifting method and the volume as a function of scale}\label{sec:first}

A contraction of $X$ onto $Y$ need not be realized by a continuous contraction in $\reals^d$, but it always is in $\reals^{2d}$, and this fact is the basis of the proof of \citet{bezdekconnelly2002} in the plane. In this section we record what their method gives in $\reals^d$ for any number of balls: an inequality between $X$ and $Y$ averaged over the scale of the configurations (Lemma~\ref{lem:beta}). We extract all our results from this inequality, and to do so we need to know how the volume of the intersection varies with the scale, which we describe first.

\subsection{Volume as a function of scale}
Throughout the paper $d\ge3$. A \emph{configuration} $P=(p_1,\ldots,p_N)$ is a finite list of points of $\reals^d$, its \emph{centers}, and repetitions are allowed. We write $p_{ij}=p_i-p_j$, and $X\to Y$ when $Y$ is a contraction of $X$, so that $Y$ is an $s$-contraction of $X$ exactly when $sX\to Y$. In a contraction $X\to Y$ we call $X$ the \emph{source} and $Y$ the \emph{target}. We set $K_P=K_P(1)$ and $V(P)=\Vol(K_P)$. Since $\Vol(K_P(r))=r^dV(P/r)$, we fix the radius at one and scale the configuration instead. The \emph{profile} of $P$ is the function
\[
 h_P(z)=V(zP)/\kappa_d\qquad(z\ge0),
\]
where $\kappa_d$ is the volume of the unit ball. Thus $h_P(0)=1$, and inequality~\eqref{eq:kp} states that $h_X(z)\le h_Y(z)$ for every $z>0$. As in the introduction, a factor $s\in(0,1]$ \emph{suffices in dimension $d$} if $h_X(1)\le h_Y(1)$ whenever $sX\to Y$ in $\reals^d$, whatever the number of points; by scaling,~\eqref{eq:kp} then holds at every radius.

Let $\rho_P$ be the circumradius of $P$, the radius of the smallest ball that contains $P$, and call the center of this ball the circumcenter of $P$. The circumcenter lies in the convex hull of the centers at distance $\rho_P$ from it, since otherwise a small translation of the ball would decrease the largest distance. For probability weights $\lambda_i$ on the centers, the sum $\nlsum_{i<j}\lambda_i\lambda_j\|p_{ij}\|^2$ is the variance of the centers about their barycenter, which is at most their second moment about the circumcenter, with equality for weights on the centers at distance $\rho_P$ whose barycenter is the circumcenter. Consequently
\begin{equation}\label{eq:rad}
 \rho_P^2=\max\Bigl\{\nlsum_{i<j}\lambda_i\lambda_j \|p_{ij}\|^2 \;:\; \lambda_i\ge0,\ \nlsum_i\lambda_i=1\Bigr\},
\end{equation}
and therefore $\rho_Y\le\rho_X$ when $X\to Y$. When the circumcenter is the origin, averaging the inequalities $\|x-p_i\|^2\le1$ with the same weights gives
\begin{equation}\label{eq:enclose}
 \|x\|^2\le 1-\rho_P^2\qquad (x\in K_P).
\end{equation}
In particular $V(P)>0$ exactly when $\rho_P<1$, so $h_P$ is positive on $[0,1/\rho_P)$ and vanishes beyond; we call $1/\rho_P$ the scale of extinction. When $V(P)>0$ we write $S_P$ for the surface area of $K_P$.

\begin{lemma}\label{lem:convex}
The profile $h_P$ is nonincreasing and convex on $[0,\infty)$, and $h_P^{1/d}$ is concave on the interval where $h_P>0$. If $V(P)>0$, then
\begin{equation}\label{eq:slope}
 -\kappa_d\,h_P'(1)=S_P-dV(P)=\int_{\partial K_P}f\dd S,
\end{equation}
where $f(x)=-\langle x-p_i,p_i\rangle$ at the points $x$ of $\partial K_P$ on the sphere about $p_i$, and
\begin{equation}\label{eq:rel-slope}
 \rho_P^2/2\le 1-dV(P)/S_P\le\rho_P .
\end{equation}
\end{lemma}
\begin{proof}
We merge repeated centers and place the circumcenter at the origin. For $0<z<1/\rho_P$ the outer unit normals of $K_{zP}$ at its boundary points on the sphere about $zp_i$ form the set
\[
 E_i(z)=\{n\in S^{d-1}:2\langle n,p_j-p_i\rangle\ge z\|p_j-p_i\|^2\ \text{for all }j\}.
\]
When $z$ increases, this part of the boundary moves with normal velocity $\langle n,p_i\rangle$, so $\kappa_d h'_P(z)=\nlsum_i\int_{E_i(z)}\langle n,p_i\rangle\dd\sigma(n)$, where $\sigma$ is the area measure of the sphere. Averaging the constraints that define $E_i(z)$ with weights whose barycenter is the origin shows that $\langle n,p_i\rangle\le0$ on $E_i(z)$. The sets $E_i(z)$ shrink as $z$ grows, so $h_P'$ is nonpositive and nondecreasing, and it stays so when $h_P$ is extended by zero beyond the scale of extinction. The concavity of $h_P^{1/d}$ follows from the Brunn--Minkowski inequality, because $(1-t)K_{z_0P}+tK_{z_1P}\subseteq K_{zP}$ for $z=(1-t)z_0+tz_1$.

For~\eqref{eq:slope}, the formula for $h_P'$ at $z=1$ gives the integral of $f$, and the divergence theorem gives $dV(P)=\int_{\partial K_P}\langle x,n\rangle\dd S$ with $\langle x,n\rangle=1-f$. For~\eqref{eq:rel-slope} we note that $2f=1-\|x\|^2+\|p_i\|^2\ge\rho_P^2$ by~\eqref{eq:enclose}, and $f\le\|p_i\|\le\rho_P$.
\end{proof}

\subsection{The lifting method, on average over the radius}
The lifting method proves~\eqref{eq:kp} for configurations of $\reals^d$ placed in a space of higher dimension. A ball of the larger space meets the translates of $\reals^d$ in balls of smaller radii, so the comparison there is a comparison in $\reals^d$ averaged over the radius, or equivalently over the scale.

\begin{lemma}[Averaged comparison]\label{lem:beta}
Let $k\ge1$ and $N\ge1$ be integers with $N\le d+k+5$ or $k\ge d-2$. Let $U_0$ be a random variable with the $\operatorname{Beta}(d/2+1,k/2)$ law, and put $W=U_0^{-1/2}$. Then every contraction $X\to Y$ of at most $N$ points in $\reals^d$ satisfies
\[
 \E h_X(zW)\le \E h_Y(zW)\qquad(z>0).
\]
\end{lemma}
\begin{proof}
We first show that $X$ and $Y$, embedded in $\reals^{d+k}$ by adding zero coordinates, satisfy~\eqref{eq:kp} there. When $N\le d+k+5$, this comparison is Theorem~1.1 of \citet{abpr2026}. When $k\ge d-2$, the motion $(x_i\cos t,y_i\sin t)$, $0\le t\le\pi/2$, is a continuous contraction in $\reals^{2d}$ from $X$ to a congruent copy of $Y$, so Theorem~1 of \citet{bezdekconnelly2002}, applied in dimension $2d-2$, gives the comparison in $\reals^{2d-2}$: along the motion the volume of the intersection in $\reals^{2d}$ does not decrease, by the variation formula of Csik\'os, and its gain is nondecreasing in the squared radius, with derivative $\pi$ times the gain in $\reals^{2d-2}$. If $d+k>2d-2$, integrating over the remaining coordinates gives the comparison in $\reals^{d+k}$.

We now slice. Fix $z>0$ and consider the balls of radius $1/z$ about the embedded centers of a configuration $P$. At height $u\in\reals^k$ in the last $k$ coordinates they meet $\reals^d$ in balls of squared radius $v/z^2$, where $v=1-z^2\|u\|^2$, and the intersection of these balls has volume $\kappa_d(v/z^2)^{d/2}h_P(z/\sqrt v)$. In polar coordinates $u$ contributes the weight $(1-v)^{k/2-1}\dd v$. After the constants common to $X$ and $Y$ are canceled, the comparison in $\reals^{d+k}$ becomes $\E h_X(zW)\le\E h_Y(zW)$.
\end{proof}

When $k=d-2$, Lemma~\ref{lem:beta} holds with no bound on $N$. A smaller $k$ gives a beta law that is more concentrated, at the price of the bound $N\le d+k+5$ on the number of balls.

\subsection{A lower bound for the curvature of the profile}
Lemma~\ref{lem:convex} bounds a profile from below by its tangents. For our sharper bounds we need a quantitative form of convexity, namely a lower bound for $h_P''$ in terms of $h_P$ and $h_P'$. We prove it in Appendix~\ref{app:curvature}, where $h_P''$ is expressed as an integral over the \emph{ridges} of $K_P$, the $(d-2)$-dimensional parts of $\partial K_P$ on which two spheres meet.

\begin{lemma}[Curvature bound]\label{lem:profile-c}
Let $P$ be a configuration with at least two distinct centers, let $t>0$ with $h_P(t)>0$, and put
\[
 m=-t h'_P(t)/h_P(t),\qquad \lambda=m/(d+m),\qquad a_1=\tfrac32[1+(d-1)\lambda],\qquad a_2=2+(d-1)\lambda.
\]
Then $h_P$ is twice continuously differentiable near $t$, and
\begin{equation}\label{eq:profile-c}
 \frac{h_P(t)h_P''(t)}{h_P'(t)^2}\ge\eta_d(m),
\end{equation}
where
\[
 \eta_d(m)=\min\Bigl\{\frac{2(d-1)}{3(d+1)+m+3d/m-m/a_1},\ \frac{d-1}{d+3+m/d+2d/m-m/a_2}\Bigr\}.
\]
Both denominators in the definition of $\eta_d$ are convex functions of $m>0$, and $0<\eta_d(m)<1$.
\end{lemma}

\section{Strict contractions}\label{sec:cuts}

Our first main result is the following.

\begin{dashedbox}
\begin{theorem}\label{thm:factor}
Let $X$ and $Y$ be configurations of $N$ points in $\reals^d$, for any $d\ge1$ and $N\ge1$, and let $s=1971/2000=0.9855$. If $\|y_i-y_j\|\le s\,\|x_i-x_j\|$ for all $i<j$, then
\[
 \Vol(K_X(r))\le \Vol(K_Y(r))\qquad\text{for every }r>0 .
\]
The same conclusion holds with $s=397/400=0.9925$ in dimension three, with $s=99/100$ in every dimension $d\ge70$, and with $s=1-1/(14\sqrt d)$ in every sufficiently large dimension.
\end{theorem}
\end{dashedbox}

The factor in Theorem~\ref{thm:factor} is fixed in advance. If we could prove~\eqref{eq:kp} for every $s$-contraction with a factor $s<1$ that may depend on $X$ and $Y$, we would prove the conjecture itself, because $tY$ is a $t$-contraction of $X$ whenever $Y$ is a contraction of $X$, and the volume is continuous in the centers.

Suppose that $sX\to Y$ and that the theorem fails at radius one, so $h_X(1)>h_Y(1)$. Lemma~\ref{lem:beta} with $k=d-2$ applies to $sX\to Y$ for every $N$ and gives $\E h_X(szW)\le\E h_Y(zW)$, where we are free to choose the scale $z$. We choose $z$ from the slope of $h_Y$ at one, so that a tangent to $h_Y^{1/d}$ bounds the average of $h_Y$ by a multiple $\omega<1$ of $h_Y(1)$. In a counterexample the average of $h_X$, taken at scales near $s$, must then fall below $\omega h_X(1)$, and the proof consists of lower bounds for this average.

Throughout this section $U_0$ has the $\operatorname{Beta}(d/2+1,(d-2)/2)$ law, $R=\sqrt{U_0}$, $W=1/R$, and $H(v)=\Pr(R\ge v)$. We write $x_+=\max(x,0)$.

\subsection{Choosing the scale}
In the next lemma we choose the scale. We encode the logarithmic slope of $h_Y$ at one in its parameter $u$.

\begin{lemma}[Centering]\label{lem:cut-test}
For $0\le u<1$ put $F=(1-uW)_+$ and
\[
 \ell(u)=\frac{\E F^{d-1}}{\E WF^{d-1}},\qquad \omega(u)=\frac{(\E F^{d-1})^d}{(\E F^d)^{d-1}} .
\]
Suppose that $sX\to Y$ with $0<s\le1$, and that $h_X(1)>h_Y(1)$. Then some $u\in[0,1)$ satisfies
\begin{equation}\label{eq:center}
 \frac u{\ell(u)}=1-\frac{dV(Y)}{S_Y}\le\rho_Y\qquad\text{and}\qquad \E h_X(s\ell(u) W)\le \omega(u)\, h_Y(1).
\end{equation}
The function $\ell$ is nondecreasing with $u<\ell(u)\le1$, the function $\omega$ is nonincreasing, and both extend continuously to $u=1$ with $\ell(1)=1$ and $\omega(1)=0$.
\end{lemma}

\begin{proof}
Both intersections have interior, because $\rho_Y\le s\rho_X<1$ by~\eqref{eq:rad}. Put $a=-h'_Y(1)/(dh_Y(1))$. Since $h_Y^{1/d}$ is concave where positive, its tangent at one gives
\[
 h_Y(z)\le h_Y(1)[1+a(1-z)]_+^d\qquad (z\ge0).
\]
By~\eqref{eq:slope} and~\eqref{eq:rel-slope}, $a/(1+a)=1-dV(Y)/S_Y\le\rho_Y$. Write $D=\E F^{d-1}$, $M=\E F^d$ and $N_1=\E WF^{d-1}$. Since $F+uW=1$ where $F>0$, we have $D=M+uN_1$, and $W\ge1$ gives $D\le N_1$, so $u<\ell\le1$. By continuity we can choose $u$ with $u/\ell(u)=a/(1+a)$. For this $u$ we have $1+a=D/M$ and $1+a(1-\ell W)=(D/M)(1-uW)$, so Lemma~\ref{lem:beta} at the scale $z=\ell$ gives
\[
 \E h_X(s\ell W)\le\E h_Y(\ell W)\le h_Y(1)(D/M)^dM=\omega\,h_Y(1),
\]
which proves~\eqref{eq:center}.

For the monotonicity put $J=\E W^2 F^{d-2}$. Differentiating under the expectation, which $\E W^2<\infty$ justifies, we find
\[
 \ell'=(d-1)(MJ-N_1^2)/N_1^2,\qquad (\log\omega)'=-d(d-1)u(MJ-N_1^2)/(MD),
\]
and $MJ\ge N_1^2$ by the Cauchy--Schwarz inequality. H\"older's inequality on the event $F>0$ gives $\omega(u)\le H(u)$, so $\omega(u)\to0$ as $u\to1$, and $\ell(u)\to1$ because $W\to1$ on that event.
\end{proof}

Convexity of $h_X$ already turns~\eqref{eq:center} into a test. Suppose every $u\in[0,1)$ has a $v\in[0,1)$ with
\begin{equation}\label{eq:basic-cut}
 H(v)\ge\omega(u)\qquad\text{and}\qquad s\,\ell(u)\,\E[W\mid R\ge v]\le1 .
\end{equation}
Then $s$ suffices in dimension $d$. Indeed, by Jensen's inequality on the event $R\ge v$ and the monotonicity of $h_X$, the left side of the second inequality in~\eqref{eq:center} is at least $H(v)h_X(s\ell\,\E[W\mid R\ge v])\ge\omega h_X(1)$, which contradicts $h_X(1)>h_Y(1)$; other radii follow by scaling $X$ and $Y$. We call~\eqref{eq:basic-cut} a \emph{linear cut} at $v$. Theorem~\ref{thm:beta-explicit} below optimizes it.

\subsection{A lower bound for the source profile}
With a linear cut we discard the part of the average of $h_X$ where $R<v$, and on the rest we use only that $h_X$ is convex. To keep the whole average we bound $h_X$ from below on both sides of the scale one. Lemma~\ref{lem:profile-c} gives such a bound once the slope of $h_X$ at one is known, and the next lemma shows that we may take this slope equal to that of $h_Y$, which $u$ records.

\begin{lemma}\label{lem:ratio-max}
Suppose that $sX\to Y$ with $0<s<1$, and that $h_X(1)>h_Y(1)$. After a common rescaling of $X$ and $Y$ these two conditions still hold, and the parameter $u$ of Lemma~\ref{lem:cut-test} satisfies
\[
 -\frac{h'_X(1)}{h_X(1)}=-\frac{h'_Y(1)}{h_Y(1)}=\frac{du}{\ell(u)-u}=:m>0.
\]
\end{lemma}
\begin{proof}
The centers of $X$ are not all equal, and $\rho_Y\le s\rho_X<\rho_X$. The ratio $h_X(t)/h_Y(t)$ is therefore continuous on $[0,1/\rho_X]$, with the value $1$ at $t=0$ and the value $0$ at $t=1/\rho_X$, and it exceeds one at $t=1$. It attains its maximum at an interior point. We rescale both configurations by this point and differentiate the ratio there. The last equality is the relation $u/\ell=a/(1+a)$ from the proof of Lemma~\ref{lem:cut-test}, where $m=da$.
\end{proof}

With $X$ rescaled as in Lemma~\ref{lem:ratio-max}, let $f(x)=h_X(1-x)/h_X(1)$ for $x\le1$, so that $f(0)=1$ and $f'(0)=m$. By Lemma~\ref{lem:profile-c} the logarithmic derivative of $f$ satisfies a differential inequality, and any function that satisfies the reverse inequality with a smaller slope at zero lies below $f$. We use piecewise quadratic functions, for which the reverse inequality is a condition at finitely many points.

\begin{lemma}\label{lem:quad-lower}
Let $I\subset(-\infty,1)$ be a compact interval with zero as an endpoint, and let $q$ be a positive, continuously differentiable, piecewise quadratic function on $I$ with $q(0)=1$ and $q'>0$. Suppose that $q'(0)\le m$ if $I$ lies to the right of zero, and $q'(0)\ge m$ if $I$ lies to the left. On each quadratic piece, with endpoints forming the set $E$, suppose that
\begin{equation}\label{eq:quad-check}
 q''\le \min_{x\in E}\eta_d\Bigl((1-x)\frac{q'(x)}{q(x)}\Bigr)\cdot\min_{x\in E}\frac{q'(x)^2}{q(x)} .
\end{equation}
Then $f\ge q$ on $I$.
\end{lemma}
\begin{proof}
On a quadratic piece the derivative of $q'^2/q$ has the sign of $2q''q-q'^2$, which is constant, so $q'^2/q$ is monotone and its minimum over the piece is attained in $E$. As $\eta_d<1$, condition~\eqref{eq:quad-check} then gives $q''q\le q'^2$, so $q$ is log-concave and $(1-x)q'/q$ decreases. Each of the two functions whose minimum is $\eta_d$ is a positive constant divided by a convex function, so the minimum of $\eta_d$ over an interval is attained at an endpoint. Hence~\eqref{eq:quad-check} holds with both minima taken over the whole piece. Write $P=(\log f)'$ and $Q=(\log q)'$. Wherever $f$ is positive, Lemma~\ref{lem:profile-c} and~\eqref{eq:quad-check} give
\[
 P'\ge \Phi(x,P),\qquad Q'\le \Phi(x,Q),\qquad \Phi(x,p)=\bigl(\eta_d((1-x)p)-1\bigr)p^2 .
\]
The function $\Phi$ is locally Lipschitz in $p>0$, so the comparison principle for scalar differential inequalities gives $P\ge Q$ to the right of zero when $P(0)\ge Q(0)$, and $P\le Q$ to the left of zero when $P(0)\le Q(0)$. Integrating from zero gives $f\ge q$ in both cases, and since $q>0$ the function $f$ cannot vanish on $I$.
\end{proof}

\subsection{Dimensions 3 to 399}
To apply Lemma~\ref{lem:quad-lower} we need the slope $m$, hence the parameter $u$, which is not known in advance. We therefore divide $[0,1]$ into cells and treat all $u$ in a cell $[u_0,u_1]$ at once, using the monotonicity of $\ell$ and $\omega$. On a cell we fix a scale $z\ge s\ell(u_1)$ and, when $0<u_0\le u_1<\ell(u_0)$, two slopes with
\[
 0<m_-\le\frac{du_0}{\ell(u_1)-u_0},\qquad m_+\ge\frac{du_1}{\ell(u_0)-u_1},
\]
so that $m_-\le m\le m_+$ by Lemma~\ref{lem:ratio-max}. In the variable $x=1-z/R$ we choose two piecewise quadratic functions as in Lemma~\ref{lem:quad-lower}, one on an interval to the right of zero with slope $m_-$ at zero, for $R\ge z$, and one on an interval to the left with slope $m_+$ at zero, for $R\le z$. Let $Q(R)$ be the resulting function of $R$, set to zero outside the two intervals. Since $h_X$ is nonincreasing and $s\ell(u)\le z$, Lemma~\ref{lem:quad-lower} gives $h_X(s\ell(u)W)\ge h_X(z/R)\ge h_X(1)\,Q(R)$. If
\begin{equation}\label{eq:quad-mass}
 \E Q(R)\ge\omega(u_0),
\end{equation}
then~\eqref{eq:center} contradicts $h_X(1)>h_Y(1)$ for every $u$ in the cell. On a cell with a linear cut as in~\eqref{eq:basic-cut}, taken with $\omega(u_0)$ and $\ell(u_1)$, no slopes are needed.

\begin{proposition}\label{prop:finite-cuts}
For each $d$ with $3\le d\le399$, the factor $s$ of Table~\ref{tab:finite} suffices in dimension $d$.
\end{proposition}

\begin{table}[htbp]
\caption{Factors that suffice in dimension $d$, by Proposition~\ref{prop:finite-cuts}. All decimals are exact.}\label{tab:finite}
\centering
\begin{tabular}{cr@{\qquad}cr@{\qquad}cr}
\toprule
$d$&$s$&$d$&$s$&$d$&$s$\\
\midrule
3&0.99250&7--15&0.98550&41--50&0.98800\\
4&0.98900&16--22&0.98570&51--60&0.98880\\
5&0.98700&23--30&0.98640&61--69&0.98950\\
6&0.98600&31--40&0.98720&70--399&0.99000\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
The proof is computer-assisted. For each $d$ we exhibit a partition of $[0,1]$ into cells, each with a linear cut or with the data $z$, $m_\pm$ and the two piecewise quadratic functions, and we verify~\eqref{eq:basic-cut} or the conditions of Lemma~\ref{lem:quad-lower} together with~\eqref{eq:quad-mass} on every cell. All cell endpoints, slopes and coefficients are dyadic rationals, the quantities $\ell$, $\omega$, $H$ and the moments of $Q(R)$ are beta integrals, and every comparison is made in integer arithmetic with outward rounding. In total there are $100\,260$ cells, of which $28\,596$ carry a linear cut and $71\,664$ carry quadratic functions, with $1\,914\,549$ quadratic pieces. Appendix~\ref{app:cells} specifies the checks and the error bounds for the integrals, and the certificates are in the supporting files.
\end{proof}

\subsection{Large dimensions and the proof of Theorem~\ref{thm:factor}}
For $d\ge400$ we replace the cells by an analysis of the linear cut~\eqref{eq:basic-cut}, in which the tangent to $h_Y^{1/d}$ is weakened to a power of the squared radius, so that all the averages become moments of one beta law.

\begin{theorem}\label{thm:beta-explicit}
Let $d\ge5$ and $n=d/2+1$. The factor $s$ with
\[
 s^2=1-\frac{3}{10\sqrt n}+\frac{51}{200n}
\]
suffices in dimension $d$. In particular $99/100$ suffices in every dimension $d\ge400$.
\end{theorem}

The proof, in Appendix~\ref{sec:beta-explicit}, optimizes the cut $v$. At a hypothetical minimum of the resulting bound over the slope, differentiation in the order of the moment eliminates the normalization of the tail, and the theorem reduces to an inequality for one value of the beta density, which we verify on a bounded range by exact interval arithmetic and beyond it analytically.

To first order the factor of Theorem~\ref{thm:beta-explicit} is $1-(0.21\ldots)/\sqrt d$. A different argument improves the coefficient $0.21\ldots$ to $1/14\approx0.071$.

\begin{theorem}\label{thm:tail-asym}
There is $d_0$ such that the factor $1-1/(14\sqrt d)$ suffices in every dimension $d\ge d_0$.
\end{theorem}

The proof, in Appendix~\ref{sec:tail-asym}, argues by contradiction along a sequence of dimensions. A counterexample must have $-\log h_X(1)$ of order $\sqrt d$, and at this size the curvature bound controls the product of the volumes of two slices at opposite heights, which is what the averaged comparison sees in the limit. The limit is an inequality for a Gaussian integral with two parameters, which we verify by exact interval arithmetic. The argument gives no explicit $d_0$.

\begin{proof}[\textbf{Proof of Theorem~\ref{thm:factor}}]
In dimension one, $\Vol(K_X(r))$ is the positive part of $2r$ minus the diameter of $X$, and in dimension two~\eqref{eq:kp} holds for all contractions~\citep{bezdekconnelly2002}. Proposition~\ref{prop:finite-cuts} covers $3\le d\le399$, and Theorem~\ref{thm:beta-explicit} covers $d\ge400$. Every factor that occurs is at least $1971/2000$, the factor in dimension three is $397/400$, and the factors in dimensions $d\ge70$ are at least $99/100$. The last assertion is Theorem~\ref{thm:tail-asym}.
\end{proof}

With a sufficient factor we can also bound from below the growth of the intersection under stronger contractions.

\begin{corollary}\label{cor:gain}
Suppose that $s>0$ suffices in dimension $d$, and let $Y$ be a $\lambda$-contraction of $X$ with $0\le\lambda\le s$. If $K_X(r)\ne\varnothing$ and $\tau=\lambda/s$, then
\[
 \Vol(K_Y(r))^{1/d}\ge \tau \Vol(K_X(r))^{1/d}+(1-\tau)\kappa_d^{1/d}r .
\]
\end{corollary}
\begin{proof}
The configuration $Y$ is an $s$-contraction of $\tau X$, so $\Vol(K_Y(r))\ge\Vol(K_{\tau X}(r))$. Moreover $\tau K_X(r)+(1-\tau)\overline B(0,r)\subseteq K_{\tau X}(r)$, and the Brunn--Minkowski inequality gives the claim.
\end{proof}

\subsection{Large radii}\label{sec:large-radii}
The factor of Theorem~\ref{thm:factor} does not depend on the radius. When the balls are large compared with the configuration, a factor closer to one suffices, because the profile is then governed by its slope at zero, and this slope is a mean width. For a configuration $P$ let $H_P(n)=\max_i\langle p_i,n\rangle$ be the support function of its convex hull, and let
\[
 w(P)=\frac{2}{d\kappa_d}\int_{S^{d-1}}H_P\dd\sigma
\]
be the mean width of the hull, where $\sigma$ is the area measure of the sphere, whose total mass is $d\kappa_d$. The mean width of the hull does not increase under a contraction, by a theorem of Sudakov, Alexander, and Capoyleas and Pach \citep[see][]{gorbovickis2013}. This link between large radii and the mean width is the basis of the theorem of \citet{gorbovickis2013} quoted in the introduction, and under an $s$-contraction it gives an explicit radius.

\begin{proposition}\label{prop:large-radii}
Let $0<s<1$, and let $Y$ be an $s$-contraction of $X$ in $\reals^d$. Then $\Vol(K_X(r))\le\Vol(K_Y(r))$ for every radius $r\ge(d-1)\rho_X/(2(1-s))$.
\end{proposition}
\begin{proof}
By scaling it suffices to prove that $h_X(z)\le h_Y(z)$ whenever $(d-1)z\rho_X\le2(1-s)$, and then $z\rho_X<1$ because $d\ge3$. We place the circumcenter of $X$ at the origin and write $H=H_{-X}$, so that $0\le H\le\rho_X$, because the origin lies in the convex hull of $X$. The origin belongs to $K_{zX}$. If $un\in K_{zX}$ with $u\ge0$ and $n\in S^{d-1}$, then $u^2-2uz\langle x_i,n\rangle+z^2\|x_i\|^2\le1$ for each $i$. Solving this quadratic inequality gives $u\le1+z\langle x_i,n\rangle$ for each $i$, and therefore $u\le1-zH(n)$. Integrating in polar coordinates, and using $(1-t)^d\le1-dt+\binom d2t^2$ for $0\le t\le1$ and $H^2\le\rho_XH$, we obtain
\[
 h_X(z)\le\frac1{d\kappa_d}\int_{S^{d-1}}(1-zH)^d\dd\sigma\le1-\frac d2\,w(X)\,z\Bigl(1-\frac{d-1}2\,z\rho_X\Bigr).
\]
For the target we let $z\to0$ in the formula for $h_P'$ in the proof of Lemma~\ref{lem:convex}. The sets $E_i(z)$ increase to the sets of directions $n$ at which $p_i$ minimizes $\langle n,p_j\rangle$ over the centers, so $\kappa_dh_P'(0)=\int_{S^{d-1}}\min_i\langle n,p_i\rangle\dd\sigma(n)$, that is, $h_P'(0)=-\tfrac d2w(P)$. Since $h_Y$ is convex, $h_Y(z)\ge1-\tfrac d2w(Y)z$. Finally $Y$ is a contraction of $sX$, so $w(Y)\le w(sX)=s\,w(X)$, and the two bounds give
\[
 h_Y(z)-h_X(z)\ge\frac d2\,w(X)\,z\Bigl(1-s-\frac{d-1}2\,z\rho_X\Bigr)\ge0 .\qedhere
\]
\end{proof}

With Proposition~\ref{prop:large-radii} we obtain a factor above $1971/2000$ only when $r>34(d-1)\rho_X$, that is, for centers that nearly coincide. It shows that the shrinkage a contraction must provide tends to zero as the radius grows.

\section{Arbitrary contractions}\label{sec:relative}

At the factor one the averaged comparison leaves no room, and we ask instead how much volume a contraction can lose. A loss can be measured against the volume of $K_X$, which may be arbitrarily small, or against the volume of one ball. We treat the two normalizations in turn. In both we use Lemma~\ref{lem:beta} with $k=\min\{N-d-5,d-2\}$ extra coordinates, the smallest number for which the lemma applies to $N\ge d+6$ points, since the beta law is then most concentrated.

\subsection{The fraction of volume retained}
For this bound we use the volume as a function of the squared radius. For a configuration $P$ with $V(P)>0$ let $F_P(t)=\Vol(K_P(\sqrt{1+t}))$ for $t\ge-1$ and $F_P(t)=0$ for $t<-1$, and let $p=F_P'(0)/F_P(0)$ be its logarithmic slope at zero. The function $F_P$ is positive exactly for $t>\rho_P^2-1$.

\begin{theorem}\label{thm:relative}
Let $N\ge d+6$, $k=\min\{N-d-5,d-2\}$ and $b=k/2$, and for $x>0$ define
\[
 D(x,b)=\frac{e^{-b}\,\Gamma(x+1)\,x^b(1+b/x)^{x+b}}{\Gamma(x+b+1)}.
\]
Let $P\to Q$ be a contraction of at most $N$ points in $\reals^d$ with $V(P)>0$. If $m>0$ satisfies
\begin{equation}\label{eq:rel-tangent}
 F_P(t)\ge V(P)\,[1+pt/m]_+^m\qquad(t\in\reals),
\end{equation}
then
\begin{equation}\label{eq:rel-ratio}
 \frac{V(Q)}{V(P)}\ge\frac{D(m,b)}{D(d,b)}\ge (1+b/m)^{-1/2}.
\end{equation}
The bound~\eqref{eq:rel-tangent} always holds with $m=1$. In particular $V(Q)/V(P)\ge\sqrt{6/(\pi e)}>0.838$ when $N=d+6$, and $V(Q)/V(P)\ge\sqrt{2/d}$ for every $N$.
\end{theorem}

\begin{proof}
The function $F_P^{1/d}$ is concave where positive, by the Brunn--Minkowski inequality and the concavity of the radius $\sqrt{1+t}$ in $t$. The function $F_P$ is convex on $\reals$. To see the convexity, we merge repeated centers and divide space according to the farthest center. In the cell of $p_i$, in polar coordinates $p_i+rn$, the directions at radius $r>0$ form the set $E_i(1/r)$ of the proof of Lemma~\ref{lem:convex}, so at $r=\sqrt{1+t}>0$,
\[
 F_P'(t)=\tfrac12 r^{d-2}\nlsum_i\sigma(E_i(1/r)).
\]
The sets $E_i(1/r)$ grow with $r$, which proves convexity, also across the zero extension. In particular $F_P'(0)=S_P/2$, and convexity gives~\eqref{eq:rel-tangent} for $m=1$.

By~\eqref{eq:rad}, $\rho_Q\le\rho_P<1$, so $q=F_Q'(0)/F_Q(0)$ is defined, and $q>0$. The concavity of $F_Q^{1/d}$ gives $F_Q(t)\le V(Q)[1+qt/d]_+^d$ on $\reals$. We now use the comparison of Lemma~\ref{lem:beta} in $\reals^{d+k}$ at the squared radius $1+T$, with $T>0$. Slicing in the last $k$ coordinates as in the proof of that lemma gives
\begin{equation}\label{eq:rel-slice}
 \int_{-\infty}^T F_P(t)(T-t)^{b-1}\dd t\le \int_{-\infty}^T F_Q(t)(T-t)^{b-1}\dd t .
\end{equation}
The integral of the power $[1+pt/m]_+^m$ against the same weight is
\[
 I_m(p,T)=(m/p)^b(1+pT/m)^{m+b}\,\mathrm B(m+1,b),
\]
where $\mathrm B$ is the beta function. At $T=b/q$ this integral is smallest over $p>0$ at $p=q$, because its logarithmic derivative in $p$ has the sign of $pT-b$, and $I_m(q,b/q)=q^{-b}e^b\Gamma(b)D(m,b)$. Applying~\eqref{eq:rel-tangent} on the left of~\eqref{eq:rel-slice} and the bound for $F_Q$ on the right, we obtain $V(P)\,I_m(q,b/q)\le V(Q)\,I_d(q,b/q)$, which is the first inequality in~\eqref{eq:rel-ratio}.

For the second inequality, comparing the power with $e^{qt}$ shows that $D(x,b)\le1$ for every $x>0$. In the other direction let $E(x)=\log\Gamma(x+1)-(x+1/2)\log x+x$. The function $E$ is convex, because the series for the trigamma function and the trapezoid bound for the integral of $(x+t)^{-2}$ over $[0,\infty)$ give $E''(x)=\nlsum_{j\ge1}(x+j)^{-2}-1/x+1/(2x^2)\ge0$, and it has a finite limit at infinity by Stirling's formula, so it is nonincreasing. Hence
\[
 D(m,b)=\sqrt{m/(m+b)}\,e^{E(m)-E(m+b)}\ge\sqrt{m/(m+b)} .
\]
For $N=d+6$ we have $b=1/2$, and~\eqref{eq:rel-ratio} with $m=1$ gives $V(Q)/V(P)\ge D(1,1/2)=\sqrt{6/(\pi e)}$. For every $N\ge d+6$ we have $b\le(d-2)/2$, so $(1+b)^{-1/2}\ge\sqrt{2/d}$, and for $N\le d+5$ no volume is lost~\citep{abpr2026}.
\end{proof}

For the exponent $m=1$ we use only the convexity of $F_P$. A larger exponent in~\eqref{eq:rel-tangent} follows from a bound on the logarithmic curvature of $F_P$, which we derive in Section~S2 of the supplement from the ridge formulas of Appendix~\ref{app:curvature}. With $\beta(P)=S_P/(dV(P))$ it gives $\log(V(Q)/V(P))\ge-kM_N\beta(P)/(2d)$ for a quantity $M_N$ of order $\log N$ (Theorem~S2.1), so the retained fraction tends to one for $d+6$ balls whenever $\beta(P)=o(d/\log d)$.

\subsection{The loss in units of one ball}\label{sec:lens}
For $N\ge1$ define
\begin{equation}\label{eq:deficit}
 D_{d,N}=\max_{X\to Y}\frac{V(X)-V(Y)}{\kappa_d},\qquad D_d=\sup_{N\ge1}D_{d,N},
\end{equation}
where the maximum is over the contractions of at most $N$ points in $\reals^d$. The maximum is attained: it is nonnegative because $Y=X$ is allowed, a configuration with $V(X)>0$ lies in a ball of radius one, as does every contraction of it, and the volume is continuous in the centers. By \citet{abpr2026}, $D_{d,d+5}=0$. For $N\ge d+6$ we keep $k=\min\{N-d-5,d-2\}$ and put
\[
 \alpha=\frac{k}{d(d+k)},
\]
so that $\alpha=1/(d(d+1))$ for $N=d+6$, and $\alpha\le1/(2d)$ for every $N$.

Our first bound converts a sufficient factor $s$ into a bound on the loss. If $X\to Y$, then $sY$ is an $s$-contraction of $X$, so the loss is at most the amount by which $V(zY)$ changes between $z=s$ and $z=1$. To bound this change we compare $K_Y$ with a lens. A pair of centers $\pm Re_1$ with $0\le R\le1$ has the profile value
\[
 \mathcal L_d(R)=B_d\int_R^1(1-w^2)^{(d-1)/2}\dd w,\qquad B_d=2\kappa_{d-1}/\kappa_d ,
\]
at scale one. By the reverse isoperimetric theorem of \citet{drachtatarko2026}, among the intersections of unit balls with a given surface area the lens has the least volume. The volume and the surface area of the lens both decrease strictly in $R$, so among the intersections of unit balls with a given volume the lens has the largest surface area.

\begin{proposition}\label{prop:lens-bound}
Let $0<s<1$, and suppose that~\eqref{eq:kp} holds for every $s$-contraction of at most $N$ points in $\reals^d$. Then
\[
 D_{d,N}\le\mathcal L_d(sR_*)-\mathcal L_d(R_*),\qquad R_*^2=\frac{1-s^{2/(d-1)}}{1-s^{2d/(d-1)}} .
\]
In particular $D_3\le3/\sqrt{476\,409}<0.004347$.
\end{proposition}
\begin{proof}
Let $X\to Y$ be a contraction of at most $N$ points. Since $sY$ is an $s$-contraction of $X$, the hypothesis gives $h_X(1)\le h_Y(s)$. We may assume that $h_X(1)>0$ and that the centers of $Y$ are not all equal, so $0<h_Y(z)<1$ for $s\le z\le1$, and we write $h_Y(z)=\mathcal L_d(R(z))$. By~\eqref{eq:slope}, applied to $zY$ and to the lens of the same volume, the bound on the surface area reads $-z h'_Y(z)\le -R(z)\mathcal L_d'(R(z))$. As $\mathcal L_d'<0$, this inequality states that $zR'(z)\le R(z)$. Hence $R(s)\ge sR(1)$, and the loss is at most $\mathcal L_d(sR(1))-\mathcal L_d(R(1))$. A brief calculation shows that $\mathcal L_d(sR)-\mathcal L_d(R)$ is largest at $R=R_*$. In dimension three the maximum is $(1-s)/\sqrt{1+s+s^2}$, and $s=397/400$ suffices there by Table~\ref{tab:finite}.
\end{proof}

For our second bound we use the averaged comparison directly, at the factor one. The bound on the surface area also bounds the curvature of every profile. Let
\[
 H_d=\sup_{0<R<1}\frac{B_d R^2(1-R^2)^{d-1}}{\int_R^1(1-w^2)^{(d-1)/2}\dd w},
\]
which is finite because the quotient is $O((1-R)^{(d-3)/2})$ near one. Since $H_d$ is the supremum of $R^2\mathcal L_d'(R)^2/\mathcal L_d(R)$, the comparison with the lens gives $z^2h_P'(z)^2/h_P(z)\le H_d$ wherever $h_P(z)>0$, and the concavity of $h_P^{1/d}$ then gives
\begin{equation}\label{eq:hbound}
 0\le z^2 h_P''(z)\le (1-1/d)\frac{z^2 h_P'(z)^2}{h_P(z)}\le (1-1/d) H_d .
\end{equation}
Here $h_P$ is twice continuously differentiable where it is positive (Lemma~\ref{lem:boost-smooth}). At the scale of extinction~\eqref{eq:enclose} gives $h_P(z)\le(1-\rho_P^2z^2)^{d/2}$, so $h_P'$ extends continuously by zero. Thus $h_P'$ is locally Lipschitz on $(0,\infty)$, and~\eqref{eq:hbound} bounds $h_P''$ almost everywhere.

\begin{proposition}\label{prop:finite}
Let $N\ge d+6$, let $W$ be as in Lemma~\ref{lem:beta} with $k=\min\{N-d-5,d-2\}$, and put $Z=W/\E W$. Then
\[
 D_{d,N}\le (1-1/d)\,H_d\,(-\E\log Z)\le (1-1/d)\,H_d\,\frac{\alpha}{4}.
\]
\end{proposition}
\begin{proof}
Integrating~\eqref{eq:hbound} twice from one bounds $h_Y(z)$ above by its tangent at one plus $(1-1/d)H_d(z-1-\log z)$. Since $\E Z=1$, Jensen's inequality and Lemma~\ref{lem:beta} give
\[
 h_X(1)\le\E h_X(Z)\le\E h_Y(Z)\le h_Y(1)+(1-1/d)H_d\,(-\E\log Z),
\]
which is the first bound. For the second, the moments of the beta law give
\[
 \E W=\frac{\Gamma((d+1)/2)\,\Gamma((d+k+2)/2)}{\Gamma((d+2)/2)\,\Gamma((d+k+1)/2)} ,
\]
and logarithmic differentiation of the beta integral gives $\E\log W$ as a difference of digamma functions. From the integral representations of $\log\Gamma$ and of the digamma function we obtain
\[
 -\E\log Z=\int_d^{d+k}\int_0^\infty e^{-xu}\,\frac{e^u-1-u}{e^{2u}-1}\dd u\dd x ,
\]
where $\log\E W$ contributes the kernel $1/(e^u+1)$ and $\E\log W$ the kernel $u/(e^{2u}-1)$. The last fraction is at most $u/4$, as the comparison of the coefficients in $4(e^u-1-u)\le u(e^{2u}-1)$ shows, and integrating $u e^{-xu}/4$ gives $\alpha/4$.
\end{proof}

In Proposition~\ref{prop:finite} we use only the sign of the curvature of $h_X$ and an upper bound for the curvature of $h_Y$. As the dimension grows, both curvatures can be estimated more precisely, and their difference gives the following bound.

\begin{theorem}\label{thm:main}
As $d\to\infty$, uniformly in $N\ge d+6$,
\[
 D_{d,N}\le (C+o(1))\,\alpha,\qquad C=\frac{12}{125}=0.096.
\]
In particular $\limsup_{d\to\infty} d\,D_d\le C/2=0.048$ and $\limsup_{d\to\infty}d^2D_{d,d+6}\le C$.
\end{theorem}

The proof is in Appendix~\ref{sec:coupled-limit}. There we compare $h_X$ and $h_Y$ at a scale where their difference is largest, so that the two slopes agree and the loss is governed by $h_Y''-h_X''$. For $h_X''$ we use the lower bound of Lemma~\ref{lem:ridge-lower}. For $h_Y''$ we use an upper bound from a trace inequality on $\partial K_Y$ (Theorem~\ref{thm:trace}), together with the distribution of the radial length of $K_Y$ in a random direction. The resulting optimization over three scalar parameters is verified by exact interval arithmetic.

\begin{aiusage}
The results in this paper were developed through extensive use of an AI assistant (OpenAI's GPT~Pro). None of the claims were obtained zero-shot: they emerged through sustained back-and-forth discussion, including failed attempts, counterexamples, audits, and repairs. The AI assistant carried out the derivations, searched for the certificates behind Table~\ref{tab:finite}, wrote the programs that verify them and the interval computations of Appendices~\ref{sec:beta-explicit}, \ref{sec:tail-asym} and~\ref{sec:coupled-limit} in integer and rational arithmetic, and ran them. The author also used AI assistants (GPT and Claude) to help organize and polish the writing.
\end{aiusage}

\aiacknowledgements

\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\begingroup
\renewcommand{\contentsname}{Appendix contents}
\tableofcontents
\endgroup

\section{Second variation and the curvature bound}\label{app:curvature}

In this appendix we prove Lemma~\ref{lem:profile-c}. Since the lemma is about the second derivative of the profile, we first differentiate the volume $V(P)$ twice in the centers, and then express the second derivative along the scaling $z\mapsto zP$ through integrals over the ridges of $K_P$. Throughout the appendix we write $G_P(z)=V(zP)=\kappa_dh_P(z)$ and $A_P=S_P-dV(P)$. For a configuration $P$ with distinct centers and $V(P)>0$, the \emph{patch} of $p_i$ is the part of $\partial K_P$ on the sphere about $p_i$. We write $S_i$ for its area, $n_i=x-p_i$ for the outer normal on it, and $f_i=-\langle n_i,p_i\rangle$, so that $A_P=\int_{\partial K_P}f\dd S$ by~\eqref{eq:slope}, where $f=f_i$ on the patch of $p_i$.

\subsection{Second variation and ridges}
For a configuration $P$ with distinct centers and $V(P)>0$, write $\ell^P_{ij}=\|p_{ij}\|$ and $b^P_{ij}=(\ell^P_{ij})^2$. The ridge $R^P_{ij}$ is the part of $K_P$ on the spheres about both $p_i$ and $p_j$. Put
\[
 J^P_{ij}=
 \frac{\mathcal H^{d-2}(R^P_{ij})}
 {\ell^P_{ij}\sqrt{1-b^P_{ij}/4}},\qquad C_P=\nlsum_{i<j} b^P_{ij}J^P_{ij}.
\]
\begin{lemma}\label{lem:boost-smooth}
The map $V$ is twice continuously differentiable on the open set of such configurations. With $n_i=x-p_i$ on sphere $i$, and $Z_{ij}=Z_i-Z_j$ for a displacement $Z$, one has
\begin{align}
 -D^2 V(P)[Z,Z]
 &=\nlsum_{i<j}\int_{R^P_{ij}}
 \frac{(n_i\cdot Z_i)(n_j\cdot Z_{ij})-(n_j\cdot Z_j)(n_i\cdot Z_{ij})}
 {\ell^P_{ij}\sqrt{1-b^P_{ij}/4}}\,\dd\mathcal H^{d-2}(x),\label{eq:boost-second}\\
 -G_P'(1)&=A_P,\qquad C_P=(d-1)A_P+G_P''(1).
 \label{eq:boost-ridge}
\end{align}
\end{lemma}

\begin{proof}
Each distance is strictly between zero and two. The derivative of $V$ in the position of the center $p_i$ is the integral of $n_i$ over its spherical patch. Indeed, keeping all other centers fixed, use radial coordinates around the old $p_i$. Along a unit direction $n$ the new outer radius of this ball is $1+t n\cdot Z_i+O(t^2)$ uniformly. The other ball indicators are continuous at the old endpoint for almost every $n$. Integrating the signed change of the radial interval proves the formula by dominated convergence. The resulting derivatives are continuous in all centers by the same null-set condition in normal coordinates.

In these coordinates the patch is defined on the unit sphere by the cuts
\[
       g_{ij}(n)=\tfrac12(\|n+p_{ij}\|^2-1)\le0
             \qquad (j\ne i).
\]
On its rim the tangential gradient of the cut has length $\ell^P_{ij}\sqrt{1-b^P_{ij}/4}$ and the derivative of the cut in the direction $Z$ is $n_j\cdot Z_{ij}$. Thus the boundary speed outward on this sphere is minus the latter divided by the former. To justify differentiation, telescope the product of the cut indicators one cut at a time. Slice the sphere by the coordinate $n\cdot p_{ij}/\ell^P_{ij}$. A change of size $O(t)$ is supported on a strip of width $O(t)$ about a level strictly between $-1$ and $1$. On each meridian its endpoint varies smoothly with locally bounded speed, by the nonzero derivative in the slicing coordinate. All other cuts have fixed limiting signs for almost every point on the rim. Indeed two distinct rim equations on the same sphere cannot coincide for distinct centers. Parallel distinct planes are disjoint, and otherwise their intersection has zero $(d-2)$-measure on the rim for $d\ge3$. Dominated convergence therefore gives the stated speed formula also after restriction by the other cuts. The rim integrals are continuous by choosing local orthonormal coordinates on the moving planes and using the same null-set argument. Hence the first derivatives are continuously differentiable. Applying the formula to the integrands $n_i\cdot Z_i$ and summing the two incident contributions gives~\eqref{eq:boost-second}.

On a unit sphere $x\cdot n_i=1+p_i\cdot n_i$. Hence divergence gives $G_P'(1)=dV(P)-S_P$, and similarly $zG_P'(z)=dG_P(z)-S_{zP}$. On scaling, each of the two patch rims for a pair of distance $\ell$ moves inwards with speed $\ell/(2\sqrt{1-\ell^2/4})$ at $z=1$. The preceding slicing proof with integrand one gives $\frac{\dd}{\dd z}S_{zP}|_{z=1}=-C_P$. Differentiation gives \eqref{eq:boost-ridge}.
\end{proof}

\subsection{Radial curvature and the offsets of the ridges}

Write $V=V(P)>0$, $S=S_P$ and $\beta=S/(dV)$, and for $G=G_P$ write
\[
 A=-G'(1)=S-dV,\qquad X_2=G''(1),\qquad X_0=A^2/V .
\]
We give boundary formulas for $X_2$ in which the origin is free to vary. Repeated centers are merged. In this notation~\eqref{eq:rel-slope} reads $\rho_P^2/2\le A/S=1-1/\beta\le\rho_P$.

For $i<j$ the ridge is the part of $K_P$ lying on both unit spheres. For this pair put
\[
 \ell=\|p_j-p_i\|,\quad v=(p_j-p_i)/\ell,\quad
 a=\sqrt{1-\ell^2/4},\quad u=(p_i+p_j)\cdot v/2 .
\]
The ridge lies on the sphere of radius $a$ about $(p_i+p_j)/2$ in the hyperplane $x\cdot v=u$. Write $\int_*$ for the sum over unordered pairs of the ridge integrals with measure $(\ell/a)\dd\mathcal H^{d-2}$. Bars denote averages of the two incident values. Set $C=\int_*1$, $A_2=\int_{\partial K_P} f^2\dd S$, and $I=\int_{\partial K_P}\|p_i\|^2\dd S$ with the index chosen patchwise.

\begin{lemma}\label{lem:rel-ridges}
The profile $G$ is $C^2$ at positive scales with positive volume, and
\begin{align}
 X_2&=\int_*\bar f,\qquad C=(d-1)A+X_2,\label{eq:rel-first}\\
 X_2&=dA_2-I-\int_* u^2+\int_*\overline{f^2}.\label{eq:rel-second}
\end{align}
If $A>0$ and $X_2\le X_0$, then
\begin{equation}\label{eq:rel-gap}
 X_0-X_2\le
 \Bigl(1+\frac{X_0}{(d-1)A}\Bigr)^2\Bigl(I+\int_*u^2\Bigr),
 \qquad C\le d\beta A .
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:boost-smooth} gives the regularity and the formula for $C$ in \eqref{eq:rel-first}. At scale $z$ the formula for $A$ applied to $zP$ expresses $-G'(z)$ as the sum of integrals of $-n\cdot p_i$ over the normal patches cut out by $n\cdot v\ge z\ell/2$. Each rim moves inward at speed $\ell/(2a)$ at one. Slicing as in the proof of that lemma gives $X_2=\int_*\bar f$.

Apply spherical divergence on each normal patch to $f_i\nabla f_i$, whose divergence is $\|p_i\|^2-df_i^2$. The patches with interior are intersections of spherical caps with piecewise smooth boundary. A patch with no interior cannot contain a positive measure part of a rim, since away from all other cuts such a point has interior points nearby. The exterior conormal on patch $i$ is $(-v+\ell n_i/2)/a$, giving normal derivative $(p_i\cdot v+\ell f_i/2)/a$. Since $f_j-f_i=\ell u$, the two incident fluxes sum, in units of $\ell/a$, to $-u^2-\bar f+\overline{f^2}$. This identity proves~\eqref{eq:rel-second}.

Now $X_2\ge0$ by the first formula at the circumcenter. For the last assertion take $A>0$, $X_2\le X_0$, and put $B=(d-1)A$ and $g(x)=Bx/(B+x)$. Since $C=B+X_2$, Cauchy--Schwarz gives $\int_*\overline{f^2}\ge X_2^2/C$, so that
\[
   g(X_2)\ge dA_2-I-\int_*u^2,\qquad
   g(X_0)\le d A^2/S\le dA_2 .
\]
The middle estimate follows by substituting $S=dV+A$. On $[0,X_0]$ one has $g'(x)\ge(1+X_0/B)^{-2}$. Also $B+X_0=(d\beta-1)A$. These facts give~\eqref{eq:rel-gap}.
\end{proof}

\begin{lemma}\label{lem:ridge-lower}
Let $P$ have circumradius $0<\rho<1$, and put $V=\kappa_d h_P(1)$, $A=-\kappa_d h_P'(1)$, $X_2=\kappa_d h_P''(1)$ and $S=S_P$. Then
\begin{equation}\label{eq:ridge-lower}
    3X_2\ge dA^2/S-\rho^2 S+(d-1)\rho^2 A .
\end{equation}
\end{lemma}

\begin{proof}
Place the circumcenter at zero. In the notation of Lemma~\ref{lem:rel-ridges}, $2f_i\ge\rho^2+\|p_i\|^2$. Thus $u^2\le\overline{\|p\|^2}\le 2\bar f-\rho^2$ on the ridge, whence
\[
  \int_*u^2\le2X_2-\rho^2((d-1)A+X_2).
\]
Substitute this into \eqref{eq:rel-second}, use Cauchy--Schwarz on $\int f^2\dd S$ and drop the nonnegative terms $\rho^2 X_2$ and $\int_*\overline{f^2}$.
\end{proof}

\subsection{Proof of the curvature bound}
\begin{proof}[\textbf{Proof of Lemma~\ref{lem:profile-c}}]
It suffices to work at $t=1$ by replacing $P$ with $tP$. Use Lemma~\ref{lem:rel-ridges}, taking the circumcenter to be zero. Write $t_i=\|p_i\|^2$, $r=\rho_P^2$ and
\[
  \lambda=A/S,\qquad J=X_2/C,\qquad B=C/S=\frac{(d-1)\lambda}{1-J},
  \qquad U=\frac1C\int_*u^2 .
\]
Here $A>0$ by \eqref{eq:rel-slope}, so $0\le J<1$. At a ridge put $w=(p_i+p_j)/2$, $b=\ell^2/4$. The vector $x-w$ is perpendicular to $v$ and has squared norm $1-b$. Since $\bar f=b-w\cdot(x-w)$, Cauchy--Schwarz gives
\[
  \bar t=b+\|w\|^2\ge u^2+b+\frac{(\bar f-b)^2}{1-b}
                         \ge u^2+\bar f^{\,2}.
\]
As $2f_i\ge r+t_i$, this bound yields $U\le2J-J^2-r$.

For another bound apply spherical divergence on each patch to $-t_i\nabla f_i$, with divergence $(d-1)t_i f_i$. The conormal derivative in Lemma~\ref{lem:rel-ridges} gives
\[
 (d-1)\int_{\partial K_P}t f\dd S
 =\int_*\big(\bar t-\overline{tf}+2u^2\big).
\]
Indeed, the extra term on adding the two fluxes is $(t_j-t_i)^2/(2\ell^2)=2u^2$ in units of $\ell/a$. Using $0\le f_i$ and $t_i\le r$ on both patches and ridges gives $\int_*(\bar t+2u^2)\le r((d-1)A+X_2)=rC$. The preceding lower bound for $\bar t$ now gives $3U\le r-J^2$.

By \eqref{eq:rel-second} and Cauchy--Schwarz,
\[
 d\lambda^2\le r+B\Bigl(J-J^2+
             \min\Bigl\{2J-J^2-r,(r-J^2)/3\Bigr\}\Bigr).
\]
For $B\ge1$ the right side is largest at the crossing $r=(3J-J^2)/2$, giving $d\lambda^2\le a_1J-J^2/2$. For $B<1$ it increases up to $r=2J-J^2$, the upper bound implied by $U\ge0$, giving $d\lambda^2\le a_2J-J^2$. In either case, writing $y=d\lambda^2$ and $(a,c)=(a_1,1/2)$ or $(a_2,1)$, respectively, gives
\[
 y\le J(a-cJ),\qquad J\ge y/a,\qquad
 \frac{J}{1-J}\ge \frac{y}{a-cy/a-y}.
\]
With $\lambda=m/(d+m)$ and $X_2V/A^2=(d-1)J/[m(1-J)]$, the last bound gives \eqref{eq:profile-c}.
\end{proof}

It remains to verify the last assertion of Lemma~\ref{lem:profile-c}. For $\alpha,\gamma>0$,
\[
 \frac{m}{\alpha+\gamma m/(d+m)}
 =\frac{m}{\alpha+\gamma}+
 \frac{\gamma d}{\alpha+\gamma}
 \frac{m}{\alpha d+(\alpha+\gamma)m}
\]
is concave in $m$. Both $a_1$ and $a_2$ have the form $\alpha+\gamma m/(d+m)$, so $-m/a_1$ and $-m/a_2$ are convex, and so are the two denominators. Moreover $m/a_1<m$ and $m/a_2<m/(d+1)+d(d-1)/(d+1)^2<m/d+1$, so each denominator exceeds its numerator, and $0<\eta_d(m)<1$.

\section{The certificate for dimensions 3 to 399}\label{app:cells}

In this appendix we specify the certificate behind Table~\ref{tab:finite} and the arithmetic that verifies it. The specification does not depend on the search that produced the data. The data themselves are in the supporting files.

\subsection{The cells and their checks}
Put $G=2^{24}$ and $U=2^{48}$. For each dimension $d$ from $3$ to $399$ the certificate consists of the factor $s$ of Table~\ref{tab:finite} and of consecutive cells $[u_0,u_1]$ that partition $[0,1]$, with endpoints in $G^{-1}\mathbb Z$. Each cell is of one of two kinds.
\begin{enumerate}
\item A \emph{linear cell} carries a cut $v\in G^{-1}\mathbb Z$. We check~\eqref{eq:basic-cut} with $\omega(u_0)$ for the required mass and $\ell(u_1)$ for the scale.
\item A \emph{quadratic cell} carries a scale $z=Z/G$, two slopes $m_-$ and $m_+$ in $U^{-1}\mathbb Z$, and two lists $\mathcal P_+$ and $\mathcal P_-$ of integer pairs $[p,K]$. We check the bounds on $z$ and $m_\pm$ required in Section~\ref{sec:cuts}. The list $\mathcal P_+$ determines the function on $R\ge z$, which starts with slope $m_-$, and $\mathcal P_-$ the function on $R\le z$, which starts with slope $m_+$. Both are written in the variable $x=1-z/R$.
\end{enumerate}
For a branch with initial slope $l/U$ we begin at $n=Z$ with $(a,b,c)=(U+l,-Zl,0)$. For each successive pair $[p,K]$ we check $0<p\le G$ and $p>n$ for $\mathcal P_+$ or $p<n$ for $\mathcal P_-$, and we set
\[
  (a,b,c)\gets (a+K,b-2Kn,c+Kn^2),\qquad
  q(x)=U^{-1}\Bigl(a+\frac b{GR}+\frac c{(GR)^2}\Bigr)
\]
between $R=n/G$ and $R=p/G$, then continue from $n=p$. The update adds $K(1-n/(GR))^2/U$ to $q$, a quadratic in $x$ with a double zero at the join, so $q$ stays continuously differentiable. At both endpoints $i=n,p$ we check the positivity of $H_i=ai^2+bi+c$ and $D_i=-bi-2c$. Indeed
\[
 Uq=H_i/i^2,\qquad Uq'=D_i/(Zi),\qquad Uq''=2c/Z^2.
\]
Thus $q'>0$ throughout, and the remaining check in Lemma~\ref{lem:quad-lower} is
\[
       2c\le\min_{i=n,p}\eta_d(D_i/H_i)\min_{i=n,p} D_i^2/H_i .
\]
Finally we check~\eqref{eq:quad-mass} by summing the integrals of the functions $q$ over their pieces. Each $q$ is a quadratic polynomial in $1/R$, so only the moments of $W$ of orders $0$, $1$, $2$ over intervals of $R$ are needed, and we write them as differences of tails.

\subsection{Bounds on the integrals}
We use the unnormalized density $r^{d+1}((1-r^2)/2)^{\nu-1}$ of $R$, with $\nu=(d-2)/2$. Set
\[
 A_{j,p}(h)=\int_0^1(1-hy)^j(1-hy/2)^{\nu-1}
                           y^{\nu-1}(1-y)^p\dd y.
\]
A tilde multiplies expectations and $\omega$ by the total mass. For $h=1-u$, substitution $r=1-hy$ gives
\[
 \ell(u)=\frac{A_{2,d-1}(h)}{A_{1,d-1}(h)},\qquad
 \widetilde\omega(u)=h^\nu A_{2,d-1}(h)
             \Bigl(\frac{A_{2,d-1}(h)}{A_{1,d}(h)}\Bigr)^{d-1}.
\]
For $h=1-v$, the unnormalized integral of $W^j$ over $R\ge v$ equals $h^\nu A_{d+1-j,0}(h)$, $j=0,1,2$. On a segment, for a positive coefficient we use the lower bound on the larger tail minus the upper bound on the smaller, and for a negative coefficient the opposite endpoints. At $v=0$ the first inequality in~\eqref{eq:basic-cut} holds by H\"older's inequality.

The arithmetic is as follows. Set $L=2d+192$ and $S=2^L$. Multiply $(1-8x)^j$ by the expansion of $(1-4x)^{\nu-1}$ through degree $L$ over the integers, checking divisibility at each binomial step. Substitution $x=hy/8$ gives the desired product. The omitted binomial coefficients in absolute value, before multiplication by $(-4)^i$, decrease from an initial value at most one, checked at $L+1$. Since $(1-hy)^j\le1$ and $\mathrm B(\nu,p+1)\le2$, the integrated error is at most $2/S$. For product coefficients $c_i$ the resulting polynomial in $h$ has coefficients
\[
  8^{-i}c_i\,\mathrm B(\nu+i,p+1),\qquad
  \mathrm B(\nu+i,p+1)=\frac{2^{p+1}p!}
                   {\nlprod_{a=0}^p(d-2+2i+2a)} .
\]
Round these down in units $1/S$ and use Horner evaluation with downward rounding in the same units. If there are $q$ coefficients and the integer result is $y$, then $SA_{j,p}(h)\in[y-2,y+2q+2]$ since $0\le h\le1$. All denominators used as lower bounds are checked positive.

Integer square root encloses $h^\nu$ in units of $2^{-6d-192}$. The quotient power in $\widetilde\omega$ is evaluated by squaring with upward rounding in units $1/S$. Use the same units as for $h^\nu$ for the final upper bound on the required mass and two-sided tail bounds, rounding outwards. All remaining comparisons are rational. These checks verify $28\,596$ linear cells and $71\,664$ quadratic cells with $1\,914\,549$ quadratic pieces, which account for all $100\,260$ cells.

A second verifier, written independently of the first, represents each function $q$ in powers of $x$ and evaluates the tails by integration by parts. With $T_j=A_{j,0}(1-v)$, the recurrence is
\[
 (2\nu+j-1)T_j=(j-1)T_{j-2}+
  2v^{j-1}\big((1+v)/2\big)^\nu \qquad (j\ge1)
\]
with zero first term on the right when $j=1$. The recurrence follows by integrating the derivative of $r^{j-1}((1-r^2)/2)^\nu$ from $v$ to $1$.

\section{An explicit factor in dimensions five and up (proof of Theorem~\ref{thm:beta-explicit})}\label{sec:beta-explicit}

We keep the notation of Theorem~\ref{thm:beta-explicit}, so $d\ge5$, $n=d/2+1$ and $s^2=1-3/(10\sqrt n)+51/(200n)$. The proof weakens the tangent bound for $h_Y$ to a power of the squared radius. The averaged comparison then involves only the moments and the tails of one beta law, and a linear cut can be optimized exactly.

\begin{proof}[\textbf{Proof of Theorem~\ref{thm:beta-explicit}}]
Suppose $0<h_Y(1)<h_X(1)<1$, as we may in a counterexample. Set $B=n-2$, $N_0=n-1$, $K=N_0+B$, and let $T$ have law $\operatorname{Beta}(n,B)$ with density $f$. Lemma~\ref{lem:beta} with $d-2$ extra coordinates gives, for every $L>0$,
\[
 \E h_X(s/\sqrt{LT})\le\E h_Y(1/\sqrt{LT}).
\]
By Lemma~\ref{lem:convex}, a tangent to $h_Y^{1/d}$ gives, for $x>0$ and some $a\ge0$,
\[
 h_Y(x^{-1/2})\le h_Y(1)[1+a(1-x^{-1/2})]_+^d
              \le h_Y(1)x^m,\qquad m=da/2 .
\]
Here $1-x^{-1/2}\le (\log x)/2$ and with the positive part we may extend by zero past extinction. If $m=0$, sending $L$ to infinity gives the contradiction $1\le h_Y(1)$.

For $m>0$ put
\[
 M_m=\E T^m,\quad P(v)=\Pr(T\ge v),\quad
 U(v)=\E[T^{-1}\mid T\ge v],\quad L=(P(v)/M_m)^{1/m}.
\]
Restricting the source integral to $T\ge v$ gives a conditional expectation at most $h_Y(1)$. By convexity and monotonicity of $h_X$, and $\E[T^{-1/2}\mid T\ge v]\le\sqrt{U(v)}$, such a bound is impossible if $L/U(v)\ge s^2$. Thus it suffices to show
\begin{equation}\label{eq:tail-opt}
 \mathcal S(m)=\max_{0\le v<1}\frac{(P(v)/M_m)^{1/m}}{U(v)}
                      \ge s^2 \qquad (m>0).
\end{equation}

\emph{\textbf{The two stationarity equations.}} The logarithmic derivative in $v$ of the objective equals
\[
 \frac{f(v)}{P(v)}\Bigl(\frac1{vU(v)}-1-\frac1m\Bigr).
\]
The product $vU(v)$ increases strictly from zero to one. Indeed, conditionally on $T\ge v$ the variable $y=\log(T/v)$ has density proportional to $e^{ny}(1-ve^y)^{B-1}$ for $0<y<-\log v$. When $v$ increases the new density divided by the old one decreases in $y$, becoming zero beyond the new endpoint. The densities thus cross once, and the expectation of $e^{-y}$ increases strictly. Hence the unique maximizing cut depends continuously on $m$ and satisfies
\begin{equation}\label{eq:tail-stat1}
               vU(v)=c:=m/(m+1).
\end{equation}
At an interior minimum in $m$, the derivative at fixed maximizing cut vanishes, by bounding difference quotients with the two neighboring maximizing cuts. Writing $p=n+m$ and $\psi=(\log\Gamma)'$, this condition gives
\begin{equation}\label{eq:tail-stat2}
       L=1/A,\qquad P(v)=M_m A^{-m},\qquad
       A=\exp\{\psi(p)-\psi(p+B)\}.
\end{equation}
In particular $A$ is the geometric mean of the $\operatorname{Beta}(p,B)$ law.

\emph{\textbf{The untrimmed range.}} Write
\begin{gather*}
 t=n^{-1/2}\le107/200,\quad b=3/10-51t/200,\quad r=(m+1)t,\\*
 \alpha=1-t^2,\quad \beta=1-2t^2,\quad Z=1+(r-t)t/2 .
\end{gather*}
Since $U(0)=K/N_0$, the cut $v=0$ suffices whenever
\begin{equation}\label{eq:tail-uncut}
           \beta(r+t-\alpha t/Z)\le 2b(\alpha+\beta)Z .
\end{equation}
To see this, we use the series $\psi'(z)=\nlsum_{j\ge0}(z+j)^{-2}$, which shows that $\psi(z)-\psi(z+B)$ is concave. Applying Jensen to its integral from $n$ to $n+m$, with midpoint $x=n+m/2=Z/t^2$, gives
\[
 M_m^{-1/m}\ge e^{\psi(x+B)-\psi(x)}
                \ge \frac{x+B}{x}+\frac{B}{2x^2}.
\]
The second inequality follows by integrating the trapezoid bound $\psi'(z)\ge1/z+1/(2z^2)$ and using $e^u\ge1+u$. Substituting $s^2=1-bt$ gives \eqref{eq:tail-uncut}. At $r=t$ the left side is $t(1-2t^2)(1+t^2)\le18/(25\sqrt5)$ and the right side exceeds $0.37$. Thus small $m$ are covered. As $m\to\infty$ we have $L\to1$ for any fixed cut, since $T$ has essential supremum one. Letting the cut tend to one gives $\liminf\mathcal S(m)\ge1$. Consequently any failure of \eqref{eq:tail-opt} yields an interior minimum below $s^2$.

\emph{\textbf{A density test.}} Fix such a minimum. Integrating $((1-v)f(v))'$ from the optimal cut to one gives $N_0 U(v)=K-(1-v)f(v)/P(v)$. By \eqref{eq:tail-stat1}--\eqref{eq:tail-stat2}, $U(v)$ is a zero of the function
\[
 D_0(u)=(1-x)f(x)A^m/M_m-K+N_0u,\qquad x=c/u ,
\]
and $U(v)>u_0=1/(A s^2)$. Every zero at $u\ge u_0$ has positive derivative. Indeed Jensen's inequality gives $A\le p/(p+B)$, so $K-N_0u\le(m+1)(u-1)$. At a zero put $H=K-N_0u>0$. Then $1<u<K/N_0<2$ and
\[
 u(u-c)D_0'(u)=N_0u(u-c)+H\big(H-K/(m+1)\big).
\]
For $m+1\ge K^2/(4N_0)$ the right side is at least $N_0u/(m+1)-K^2/[4(m+1)^2]>0$. Otherwise use $H\le(m+1)(u-1)$ and $K=N_0u+H$ to bound it below by
\[
 N_0u/(m+1)+H^2-H(u-1)
 \ge 4N_0^2/K^2-(u-1)^2/4>0 .
\]
It remains to show $D_0(u_0)>0$, which precludes a first zero to the right of $u_0$.

Put $P_*=\alpha+rt=t^2p$, $D=P_*+\beta$, $k=P_*-t^2/2$ and $y=b+(1-bt)/r$, so $c/u_0=A(1-ty)$. Applying the preceding exponential bound at $x=p$ gives
\[
 \frac{tP_*}{\beta}(K-N_0u_0)
 \le Q:=r-\frac{\alpha}{1-bt}
                \Bigl(\frac{Db}{\beta}+\frac{t}{2P_*}\Bigr).
\]
The midpoint integral bound on the trigamma series is $\psi'(z)\le1/(z-1/2)$ for $z>1/2$, whence $A\ge(p-1/2)/(p+B-1/2)$. At $u_0$ the density term in $D_0$ equals
\[
 \frac{A^{p-1}(1-A)^B}{\mathrm B(p,B)}
 (1-ty)^{N_0}\Bigl(1+\frac{A}{1-A}ty\Bigr)^B .
\]
The first numerator decreases throughout the permitted range of $A$, since its mode is $(p-1)/(p+B-1)$. Substitute $p/(p+B)$ there and use $A/(1-A)\ge k/\beta$ in the last factor. Stirling's bounds $0<\log\Gamma(x)-(x-1/2)\log x+x-\frac12\log(2\pi)<1/(12x)$ give
\begin{align}
 \frac{tP_*}{\beta}D_0(u_0)&\ge J-Q,\qquad
 J=\sqrt{\frac{P_*D}{2\pi\beta}}\exp(E),\label{eq:tail-J}\\
 E&=N_0\log(1-ty)+B\log(1+kty/\beta)
       -\frac{t^2}{12}\Bigl(\frac1{P_*}+\frac1\beta\Bigr).\notag
\end{align}

\emph{\textbf{The range $r\ge8$.}} Here $J/r$ increases in $r$. In fact, using $y'=-(1-bt)/r^2$ and $1-ty=(1-bt)(1-t/r)$, the sum of the two logarithmic terms in $E$ has derivative
\[
 \frac{y+y'\{r-t/2-(k/\beta)(\alpha+\beta)y\}/(1-ty)}{1+kty/\beta}.
\]
The Stirling correction has positive derivative, so
\[
 rE'\ge\frac{b(1-t/r)-t/[2r(r-t)]}{1/r+(k/r)ty/\beta}.
\]
For $t$ in $[0,1/4]$, $[1/4,2/5]$, $[2/5,107/200]$ the right side exceeds $5/4,3/4,17/50$, respectively. These bounds follow by taking $r\ge8$, $k/r\le1/8+t$, $y\le b+1/8$ and bounding each factor at the appropriate endpoint. Each exceeds
\[
 \tfrac12\Bigl(\alpha/P_*+(\alpha+\beta)/D\Bigr)
 \le\tfrac12\Bigl((1+8t)^{-1}+2/(2+8t)\Bigr),
\]
which proves the claim by logarithmic differentiation. It suffices that $J>8$ at $r=8$, since $Q<r$.

\emph{\textbf{The bounded range and the certificate.}} To avoid cancellation at $t=0$ use the identity
\[
 E=(r-t/2)y-\alpha y^2 g(ty)
      -\frac{k^2 y^2}{\beta}j(kty/\beta)
      -\frac{t^2}{12}\Bigl(\frac1{P_*}+\frac1\beta\Bigr)
\]
where $g(z)=\int_0^1 u/(1-zu)\dd u$ increases and $j(x)=\int_0^1 u/(1+xu)\dd u$ decreases. Use the bounds
\[
 g(z)\le\nlsum_{i=0}^6\frac{z^i}{i+2}+\frac{z^7}{9(1-z)},\qquad
 j(x)\le\frac1{2+x}-\frac{2x}{3(2+x)^3}-\frac{2x^3}{5(2+x)^5}.
\]
The first follows from the geometric series, the second from $j(x)=(x-\log(1+x))/x^2$ and three terms of $2\operatorname{arctanh}(x/(2+x))$, with continuity at zero.

The exact calculation starts with $[0,107/200]\times[0,8]$ in $(t,r)$. Discard boxes with $r\le t$ or certified by \eqref{eq:tail-uncut}. Otherwise use the lower endpoint for the positive product in $E$ and upper bounds for the subtracted terms, evaluating the displayed bounds for $g,j$ at the upper and lower argument endpoints, respectively. If the upper bound on $Q$ is positive, compare squares in \eqref{eq:tail-J} using $2\pi<44/7$. For a lower bound $E_->-4096$, bound $\exp(E)$ below by $(1+E_-/4096)^{4096}$, rounding down to multiples of $10^{-14}$ before and after each squaring. Bisect undecided boxes along the longer of the $8t,r$ intervals. The check terminates with $51\,340$ boxes at depth at most $23$. The same procedure on the edge $r=8$, comparing $J$ directly with $8$, takes $20$ intervals at depth at most $7$. The two computations prove $D_0(u_0)>0$.

Finally $1-3t/10+51t^2/200$ decreases in $t$ on the stated range, and at $t=1/\sqrt{201}$ exceeds $(99/100)^2$.
\end{proof}

\begin{remark}[A second calculation for the unbounded range]
In a second, independent calculation we cover $d\ge400$ by repeating the density test throughout $0\le t\le1/14$. There we use $g(z)\le1/2+z/(3(1-z))$ and $j(x)\le1/2-x/(3(1+x))$, from the series and integral respectively, and the degree-eleven Taylor lower bound on the exponential. The calculation runs over $3\,859$ rectangles and a single edge interval.
\end{remark}

\section{The asymptotic factor (proof of Theorem~\ref{thm:tail-asym})}\label{sec:tail-asym}

We argue by contradiction along a sequence of dimensions. A counterexample must have $-\log h_X(1)$ of order $\sqrt d$, and at this size a differential inequality for the profile, which we derive from the ridge formulas of Appendix~\ref{app:curvature}, bounds from below the product of the volumes of two slices at opposite heights. The factor $s$ displaces both slices in the same direction, and the product keeps this displacement.

\subsection{Radial lengths and small losses}

Write $H_P(z)=-d^{-1}\log h_P(z)$ before extinction. Put the circumcenter of $P$ at zero. For $0<z<1/\rho_P$ let $L$ be the radial length of $K_{zP}$ in a uniform direction $v$. The weights that attain~\eqref{eq:rad} give
\[
 1-z\rho_P\le L\le \sqrt{1-z^2\rho_P^2},\qquad
 h_P(z)=\E L^d.
\]
Differentiating $\|Lv-zp_i\|^2=1$ at the active ball gives
\[
 -zL'/L=\frac{1-L^2+z^2\|p_i\|^2}{1+L^2-z^2\|p_i\|^2}.
\]
After merging duplicates, ties occur on a null set of rays, and the denominator is at least $2(1-z\rho_P)$, so differentiation under the integral is valid. Denote expectation weighted by $L^d$ by $\E_*$. Jensen for $u\log u$ gives $\E_*[-\log L]\le H_P(z)$. Using $1-L^2\le-2\log L$ and the convexity of $H_P$ with $H_P(0)=0$, we obtain
\begin{equation}\label{eq:tail-radial}
 H_P(z)\le zH'_P(z)\le\frac{H_P(z)+z^2\rho_P^2/2}{1-z\rho_P}.
\end{equation}

\begin{lemma}\label{lem:tail-small}
Suppose $d\ge3$, $0<s\le1$, $sX\to Y$ and $0<h_Y(1)<h_X(1)<1$. Write $\rho=\rho_X$, $H=H_X(1)$, $S=2d/(d+2)$ and $\theta_d=\sqrt{(d-1)(d+2)}/d$. Then
\begin{equation}\label{eq:small-loss}
 s>\frac{1-S^2 [1+(1-\rho)^{-2}]^2 H/32}{\theta_d}.
\end{equation}
\end{lemma}
\begin{proof}
Put $m=dH'_Y(1)$, $\Delta=d(H_Y(1)-H)>0$ and $m_*=m-\Delta$. Convexity gives $m_*\ge dH>0$ and for $z>0$
\[
 h_Y(z)\le h_X(1)e^{m(1-z)-\Delta}
              <h_X(1)e^{m_*(1-z)} .
\]
For the radial length of the target at $z=1$, use $\rho_Y\le\rho$ to get
\[
 -L'/L+\log L
 \le\frac{1-L^2+\rho^2}{1+L^2-\rho^2}+\log L
 \le\frac{\rho}{1-\rho}+\log(1-\rho)
 \le\frac{\rho^2}{2(1-\rho)^2}.
\]
The middle function decreases on $[1-\rho,1]$ since $1+L^2-\rho^2\le2L$. The last bound follows by integrating $t/(1-t)^2$. Averaging with weight $L^d$, then using $\rho^2\le2H$, gives $m_*\le dH[1+(1-\rho)^{-2}]$.

Take $T/S\sim\operatorname{Beta}(d/2+1,d/2-1)$, so $\E T=1$ and $\E T^{-1}=\theta_d^2$. For $M(t)=\E e^{t(T-1)}$, integration by parts against the beta density gives
\[
 M'(t)=\frac{t}{d}\E[T(S-T)e^{t(T-1)}]
       \le \frac{tS^2}{4d}M(t)\qquad(t\ge0).
\]
If $s\theta_d\le1$, convexity of $H_X$, Jensen for $h_X$, Lemma~\ref{lem:beta} and $1-T^{-1/2}\le(T-1)/2$ yield
\begin{align*}
 h_X(1)e^{dH(1-s\theta_d)}
 &\le h_X(s\theta_d)\le\E h_X(s/\sqrt T)
        \le\E h_Y(1/\sqrt T)\\
 &< h_X(1)M(m_*/2)\le h_X(1)e^{m_*^2 S^2/(32d)} .
\end{align*}
This chain implies~\eqref{eq:small-loss}, which is immediate if $s\theta_d>1$.
\end{proof}

\subsection{Centering the two slices}

Assume toward a contradiction that the theorem fails along a sequence $d\to\infty$. Write $c=1/14$, $r=2c$, $s=1-c/\sqrt d$, $u=h_X(1)^{1/d}$ and $\rho=\rho_X$. Pass to a subsequence so that
\[
 U_d=\tfrac12\sqrt d\, H_X(1)\longrightarrow U,\qquad
 l_d=\tfrac14\sqrt d\,\rho^2\longrightarrow l
\]
in $[0,\infty]$. Here $l_d\le U_d$, and \eqref{eq:small-loss} excludes $U=0$, as then $\rho\to0$ and the right side is $1-o(d^{-1/2})$.

The $d$th root of $v^{d/2}h_Y(1/\sqrt v)$ is concave in the radius $\sqrt v$ for $\sqrt v>\rho_Y$, by Minkowski interpolation. Its slope at one is at least one, since adding a ball of radius $t$ to $K_Y$ gives a subset of $K_Y(1+t)$. Taking the supporting slope divided by $u$ as $a\ge 1/u$ and increasing the value at one to $u$ gives
\[
 v^{d/2}h_Y(1/\sqrt v)\le u^d[1+a(\sqrt v-1)]_+^d.
\]
Apply Lemma~\ref{lem:beta} with $d-2$ extra coordinates, squared radius $S=1+(d-4)/(da)$, and $v=1+w/(a\sqrt d)$. Cancelling common factors gives
\begin{equation}\label{eq:tail-centered}
 \int K_d(w)v^{d/2}\frac{h_X(s/\sqrt v)}{u^d}\dd w
 \le\int K_d(w)[1+a(\sqrt v-1)]_+^d\dd w,
\end{equation}
where $K_d(w)=(1-w\sqrt d/(d-4))^{(d-4)/2}$ and both integrands are extended by zero outside $0<v<S$.

Pass to a further subsequence with $1/a\to b\in[0,1]$. At fixed $w$ the right integrand converges to $e^{-(3+b)w^2/8}$. Indeed the terms $\pm w\sqrt d/2$ in its logarithm cancel, and the quadratic terms are $-w^2/4$ and $-(1+b)w^2/8$ in the limit. For $w\ge0$ use $\log(1-t)\le-t-t^2/2$ in the kernel and $a(\sqrt v-1)\le w/(2\sqrt d)$ in the power to dominate the product by $e^{-w^2/4}$. For $w<0$ use the quadratic bound in the power and the linear one in the kernel, obtaining $e^{-w^2/8}$.

Pair $w$ and $-w$ on the left by the arithmetic-geometric mean inequality. With $v_\pm=1\pm w/(a\sqrt d)$,
\begin{equation}\label{eq:tail-source-kernel}
 \sqrt{K_d(w)K_d(-w)}(v_+v_-)^{d/4}
                       \longrightarrow e^{-(1+b^2)w^2/4}.
\end{equation}
For $0<w<c$, both $1-s/\sqrt{v_\pm}\ge c/(3\sqrt d)$ eventually. For $z\le1$ root concavity gives $h_X(z)/u^d\ge[1+(u^{-1}-1)(1-z)]^d$. Thus if $U=\infty$ both ratios are at least $(1+2cU_d/(3d))^d\to\infty$. Fatou's lemma contradicts the finite limit on the right of \eqref{eq:tail-centered}. Hence $0<U<\infty$ and $0\le l\le U$.

\subsection{Concentration of the radial deficit}

Take
\[
 z=z_t=1-t/(2\sqrt d),\qquad f(t)=h_X(z_t)/u^d,\qquad
 p(t)=(\log f)'(t)=\sqrt d\,H'_X(z_t)/2.
\]
We work on any fixed compact interval of $t$, and may assume it contains zero. All errors are uniform on this interval. In particular $\rho=O(d^{-1/4})$, and \eqref{eq:tail-radial} first gives $H_X(z_t)=H_X(1)+O(d^{-1})$ by integration, since $H_X'(z)\le C(H_X(z)+\rho^2)$ near one. Hence $U-o(1)\le p(t)\le U+l+o(1)$.

For the radial length $L=L(v,z)$ write $\mu_t$ for spherical probability reweighted by $L^d$. Set
\[
  m=\tfrac{\sqrt d}4(1-L^2),\qquad M_d(t)=\E_{\mu_t}m .
\]
In the following choice of slope parameter we use the average depth of the boundary. It will serve both in a differential inequality and as a lower bound on $p$.

\begin{lemma}\label{lem:tail-depth}
Along a further subsequence there is $M\in[U/2,U]$ with $M_d(t)=M+o(1)$, and
\begin{equation}\label{eq:tail-p}
 M-o(1)\le p(t)\le 2M+o(1),\qquad
 p'(t)\ge-\tfrac23 p(t)(p(t)-M)-o(1).
\end{equation}
\end{lemma}
\begin{proof}
First, $\operatorname{Var}_{\mu_t} m=O(\rho^2)$. Indeed $\log L$ is the minimum of the functions
\[
 g_i(v)=\tfrac12\log(1-z^2\|x_i\|^2)
  +\operatorname{arsinh}\!\Bigl(\frac{zv\cdot x_i}{\sqrt{1-z^2\|x_i\|^2}}\Bigr).
\]
Each has spherical gradient and Hessian of norm $O(\rho)$ since the same is true of $v\cdot x_i$. Replace their minimum temporarily by $g=-a^{-1}\log\nlsum_i e^{-a g_i}$, $a>0$. Then $\|\nabla g\|=O(\rho)$ and $\nabla^2g\le C\rho I$ since the extra covariance term is negative semidefinite. For the smooth density proportional to $e^{dg}$ on $S^{d-1}$ the Poincar\'e constant is at most $(d-2-Cd\rho)^{-1}$ for large $d$. To recall the argument, let $\mathcal L=\Delta+d\nabla g\cdot\nabla$. Integrating the Bochner identity against this probability $\mu$ gives
\[
 \int(\mathcal L w)^2\dd\mu
 =\int \Bigl(\|\nabla^2 w\|^2+(d-2)\|\nabla w\|^2
             -d\nabla^2 g[\nabla w,\nabla w]\Bigr)\dd\mu .
\]
For a first nonconstant eigenfunction of $-\mathcal L$, the left side is its eigenvalue times $\int\|\nabla w\|^2\dd\mu$ by integration by parts. The Rayleigh quotient on the compact sphere gives the claimed Poincar\'e bound. Apply it to $\sqrt d(1-e^{2g})/4$, whose gradient is $O(\sqrt d\,\rho)$ as $g\le\log L\le0$. Sending $a\to\infty$ at fixed $d$ gives the variance bound by uniform convergence.

On the active patch of $P=zX$ use $F_i$ for the scalar
\[
 F_i=-n_i\cdot zx_i,\qquad B_i=\tfrac{\sqrt d}2 F_i
             =m+\tfrac{\sqrt d}4 z^2\|x_i\|^2 .
\]
We have $m\le B_i\le2m$ by \eqref{eq:enclose}, and $F_i\le z\rho=o(1)$. Differentiation along a ray gives
\[
  R:=\partial_t\log L^d=\frac{B_i}{z(1-F_i)},\qquad
  p(t)=\E_{\mu_t}R .
\]
Since $0\le M_d(t)\le\sqrt d\,H_X(z)/2$ by Jensen, both $m$ and $R$ are bounded in $L^2(\mu_t)$. Therefore
\[
 M_d'(t)=-\E_{\mu_t}\frac{L^2R}{2\sqrt d}
              +\operatorname{Cov}_{\mu_t}(m,R)=o(1).
\]
Here differentiation is justified as in \eqref{eq:tail-radial}. Take a subsequence on which $M_d(0)\to M$. The bounds on $B_i$ give the two bounds on $p$ and $U/2\le M\le U$.

For the last estimate we keep the variable radial deficit in the proof of Lemma~\ref{lem:ridge-lower}. Use its notation for $P=zX$, with $F_i$ for $f_i$, and let $m_0=(1-\|x\|^2)/2$ on the boundary. Since $m_0=F_i-\|zx_i\|^2/2$ on patch $i$ and $m_0$ is continuous across ridges, spherical divergence for $m_0\nabla F_i$ gives
\[
 \int_* m_0(1-\bar F)
       =(d-1)\int m_0 F_i\dd S-\int\|\nabla F_i\|^2\dd S.
\]
Indeed the conormal derivatives in the proof of Lemma~\ref{lem:rel-ridges} sum to $-1+\bar F$ in the ridge measure. Thus $\int_*m_0\ge(d-1)\int m_0F_i\dd S-I$. The squared ridge offset in \eqref{eq:rel-second} is at most $2\bar F-2m_0$, so that
\[
 3X_2\ge d A^2/S+2(d-1)\int m_0F_i\dd S-3I.
\]
Surface probability is proportional to $(1-F_i)^{-1}\dd\mu_t$ by radial projection. Consequently $d\int m_0F_i\dd S/(4S)=\E_{\mu_t}(mB_i)+o(1)=M p(t)+o(1)$ by the variance bound and Cauchy--Schwarz. Also $I/S\le z^2\rho^2=o(1)$, $A/V=2z\sqrt d\,p(t)$ and $S/V=d+O(\sqrt d)$. Dividing by $4dz^2V$ gives $3f''/f\ge p^2+2Mp+o(1)$, proving \eqref{eq:tail-p}.
\end{proof}
\subsection{A lower envelope for the paired slices}

Set $k=2/3$. For $h\in[1,2]$ put
\[
 g_h(x)=
 \begin{cases}
  1+h(e^{kx}-1),&h e^{kx}\ge 2(h-1),\\
  h^2 e^{2kx}/(4(h-1)),&h e^{kx}<2(h-1).
 \end{cases}
\]
Choose a further subsequence with $p(0)/M\to h$. We claim that for every fixed $t$,
\begin{equation}\label{eq:tail-envelope}
                   \liminf f(t)^k\ge g_h(Mt).
\end{equation}
In fact $G=f^k$ is bounded on compact intervals by \eqref{eq:tail-p}, with $G''\ge kM G'-o(1)$. Integrating the bound for $(e^{-kMt}G')'$ on either side of zero gives $G(t)\ge 1+h(e^{kMt}-1)-o(1)$. For the second branch, apply this bound at $Mt_0=k^{-1}\log(2(h-1)/h)$, obtaining $G(t_0)\ge h-1-o(1)$. Integrating $G'/G\le2kM+o(1)$ from $t<t_0$ to $t_0$ gives the claim.

Write $r=1/7$ as above and
\[
 D(M,h,w)=\big[g_h(M(r+w))g_h(M(r-w))\big]^{3/4}.
\]
It is nonincreasing in $w\ge0$ since $\log g_h$ is concave, with matching first derivatives at the join. At $z=s/\sqrt{v_\pm}$ the coordinate $t$ tends to $r\pm bw$. By the bounds on $p$ we may replace the arguments of $\log f$ by these limits with $o(1)$ error for fixed $w$. By Fatou's lemma applied to the paired integrand in \eqref{eq:tail-centered}, using \eqref{eq:tail-source-kernel} and \eqref{eq:tail-envelope},
\[
 \int_0^\infty e^{-(1+b^2)w^2/4}D(M,h,bw)\dd w
             \le\int_0^\infty e^{-(3+b)w^2/8}\dd w .
\]
Here $2(1+b^2)\le3+b$. Under the normalized law on the right, $bw$ is distributed as $2b|W|/\sqrt{3+b}$ for a standard normal $W$. Since $2b/\sqrt{3+b}\le1$, monotonicity gives
\begin{equation}\label{eq:tail-normal}
                       \E D(M,h,|W|)\le1 .
\end{equation}

The endpoints of the $M$ range admit elementary estimates. For $0<M\le1/5$, the derivative of $k^{-1}\log g_h(Mt)$ lies in $[M,2M]$ and its second derivative is at least $-4M^2/3$ on each smooth piece. Thus $\log D(M,h,w)\ge rM-2M^2w^2/3$. Jensen contradicts \eqref{eq:tail-normal} since $rM-2M^2/3>0$. For $M\ge16$, use $\Pr(|W|\le r)\ge\sqrt{2/\pi}\,r(1-r^2/2)>1/9$ and $D(M,h,r)\ge e^{rM}\ge e^{16/7}>9$.

\subsection{Verification of the normal integral}

\begin{lemma}\label{lem:tail-certificate}
For $1/5\le M\le16$, $1\le h\le2$ and $r=1/7$, $\E D(M,h,|W|)>1$.
\end{lemma}
\begin{proof}
The proof is an integer computation, which we specify. On $0\le w\le5$ let
\[
        F(M,h,w)=\sqrt{2/\pi}\,e^{-w^2/2}D(M,h,w).
\]
For $1\le h\le17/16$ use a single lower bound, replacing $g_h(x)$ by $g_1(x)$ for $x\ge0$ and by $g_{17/16}(x)$ for $x<0$. The replacement is valid by monotonicity in $h$ on the respective half-lines. Its logarithm is still concave in $x$, with a downward slope jump at zero. For the remaining $h$ retain $F$ itself. We have
\begin{equation}\label{eq:tail-interp}
 F_{MM}\le8F,\qquad F_{ww}\le169F,\qquad
 F_{hh}\le\frac{21}{16(h-1)^2}F\quad(h\ge17/16).
\end{equation}
Indeed, put $\phi(x)=\tfrac34\log g_h(x)$. By concavity and $1/2\le\phi'\le1$, the logarithmic derivatives in $M,w$ have absolute values at most $2r+w/2$ and $w+M/2$, respectively. For fixed $x$, $\partial_h\log g_h(x)$ lies in $[0,1/h]$ if $x\ge0$ and in $[-1/(h-1),0]$ otherwise, with second derivative at most zero and $1/(h-1)^2$, respectively. As at most one argument is negative and $2/h\le1/(h-1)$, these estimates give the last bound. The inequalities hold across the joins since first derivatives match or jump down.

If a positive function satisfies $F''\le A F$ on an interval of length $b$, it dominates its linear interpolant times $1-Ab^2/6$. For $A>0$, comparison with the solution of $y''=Ay$ having the same endpoint values gives the factor $x/\sinh x$ with $x=b\sqrt A$. Indeed the difference cannot have a negative interior minimum, and the interpolation weights for $y$ are $\sinh(tx)/\sinh x$ and $\sinh((1-t)x)/\sinh x$ at fraction $t$. Now $x/\sinh x\ge 1-x^2/6$ by the series for $\sinh x$. For $A=0$ use concavity.

Apply this estimate successively in $w,M,h$ with \eqref{eq:tail-interp}. In $w$ integrate the interpolants on the mesh $1/896$, giving the trapezoid sum times $1-169/(6\cdot896^2)$. On a parameter rectangle take the minimum of those bounds at the corners, multiplied by the two remaining factors, using the left endpoint of the $h$ interval in \eqref{eq:tail-interp}. For the single bound at small $h$ omit the $h$ factor.

The arithmetic is carried out with denominator $2^{64}$. Start the density at $0.79788<\sqrt{2/\pi}$ and form successive terms by multiplying by the degree-five Taylor lower bound on $\exp(-(2j-1)/(2\cdot896^2))$. For $e^{kx}$ use powers of the degree-seven Taylor lower bounds on $\exp(\pm kM/896)$, since $896r$ is integral. The normalization is verified using $\pi=16\arctan(1/5)-4\arctan(1/239)$ with five and two terms, respectively, of the alternating series for $\arctan$, giving $\pi<355/113$. Round down at each multiplication and in evaluating $g_h$, which increases in $e^{kx}$. Obtain the $3/4$ power by cubing and taking two integer square roots with downward rounding.

Start with $M\in[1/5,16]$ and the single small-$h$ case or one of the four intervals with consecutive dyadic endpoints for $h-1\in[1/16,1]$. Bisect undecided rectangles in the variable with larger interpolation error, rounding the midpoint down on grids of denominators $5\cdot2^{14}$ and $2^{16}$ for $M,h$, respectively. The check ends with $1\,580$ rectangles, all lower bounds above $1+9.75\cdot10^{-7}$.
\end{proof}

\begin{proof}[\textbf{Conclusion of the proof of Theorem~\ref{thm:tail-asym}}]
Lemma~\ref{lem:tail-certificate} and the endpoint estimates contradict \eqref{eq:tail-normal} in every case.
\end{proof}

\section{The asymptotic loss bound (proof of Theorem~\ref{thm:main})}\label{sec:coupled-limit}

In Proposition~\ref{prop:finite} we use only the sign of $h_X''$ and one upper bound for $h_Y''$. To prove Theorem~\ref{thm:main} we compare the two profiles at a scale where $h_X-h_Y$ is largest. The two slopes agree there, so the loss is governed by the difference $h_Y''-h_X''$ of the curvatures. For $h_X''$ we have the lower bound of Lemma~\ref{lem:ridge-lower}. For $h_Y''$ we need an upper bound, and we obtain it from an estimate for the Hessian of the volume in terms of the boundary of the intersection, which we prove first.

\subsection{A boundary estimate for the volume Hessian}\label{sec:ste}

Let $P$ have distinct centers and $V=V(P)>0$, and let $S_i$ be the areas of its patches, as in Appendix~\ref{app:curvature}. Set $S=S_P$, $m=A_P/V$, and
\[
  \bar p=\frac1S\nlsum_i S_i p_i,\qquad
  b=\frac1V\nlsum_i S_i\|p_i-\bar p\|^2 .
\]
For a displacement $Z$ let $\bar Z=\sum S_i Z_i/S$. We first estimate the Hessian in an arbitrary direction. In the radial case we will also use a cross term in the estimate.

\begin{theorem}\label{thm:trace}
If $P$ has at least two distinct centers, then $0<b<m$. One has
\begin{equation}\label{eq:trace}
 -V D^2\log V(P)[Z,Z]\ \ge\ \frac12\nlsum_i S_i\|Z_i-\bar Z\|^2,
\end{equation}
strictly if the $Z_i$ differ on centers whose patches have positive area. In the radial direction,
\begin{equation}\label{eq:ste-strengthened}
       \frac{G_P''(1)}{V}\le m^2-\frac{mb}{2m-b}.
\end{equation}
\end{theorem}

\begin{proof}
At a regular boundary point $x$ with outer normal $n$ put $W=x-n$. This vector is the center of the active ball. A bar denotes surface mean, so $\bar W=\bar x=\bar p$ by divergence. For two independent surface points $x,x'$ the farthest-site inequalities give
\[
                   (x-x')\cdot(W-W')\le0,
\]
strictly when their unique farthest centers differ. At least two centers have patches of positive area: on the patch of $p_i$ we have $\langle n_i,p_j-p_i\rangle\ge\|p_{ij}\|^2/2>0$ for every $j\ne i$, so a single patch of positive area would contradict $\int_{\partial K_P}n\dd S=0$. Hence $b>0$. Averaging and using $\int x\cdot n\dd S=dV$ gives
\[
        V(b-m)=\int_{\partial K_P}(x-\bar x)\cdot(W-\bar W)\dd S<0 .
\]

\smallskip\noindent\emph{\textbf{A trace inequality.}} We give the Euclidean argument needed here. For a sharp Steklov bound in a more general setting see \citet{xiaxiong2024}. Suppose $\Omega=\{G<0\}$ is a bounded smooth convex domain, with $G$ smooth, $D^2G\ge I$ and $0<G_n\le1$ on the boundary. For any smooth harmonic $f$, integration of the divergence of $(\nabla G\cdot\nabla f)\nabla f$ gives
\[
 \int_{\partial\Omega}G_n f_n^2\dd S
     =\int_\Omega \big(D^2G[\nabla f,\nabla f]-G\|D^2 f\|^2\big)\dd x
     \ge \int_\Omega \|\nabla f\|^2\dd x .
\]
Here $G$ vanishes on the boundary and $\Delta\|\nabla f\|^2=2\|D^2f\|^2$. For smooth $u$ take the harmonic Neumann solution with $f_n=u-\bar u$. Compatibility holds by definition of the mean. Integration by parts and Cauchy--Schwarz give
\[
  \int_{\partial\Omega}(u-\bar u)^2\dd S
   =\int_\Omega \nabla u\cdot\nabla f\dd x
   \le \Bigl(\int_\Omega \|\nabla u\|^2\dd x\Bigr)^{1/2}
        \Bigl(\int_{\partial\Omega}(u-\bar u)^2\dd S\Bigr)^{1/2}.
\]
In particular the vector-valued quadratic form
\[
             \mathcal D[U]=\int_\Omega \|DU\|^2\dd x-
                             \int_{\partial\Omega}\|U-\bar U\|^2\dd S
\]
is nonnegative. Matrix norms are Frobenius norms.

\smallskip\noindent\emph{\textbf{Smooth approximation.}} Set $p_i(t)=p_i+tZ_i$. For small $|t|$ and large $\beta$ let
\[
 G(x,t)=\beta^{-1}\log\nlsum_i
       \exp\!\Bigl(\frac{\beta}{2}(\|x-p_i(t)\|^2-1)\Bigr),\qquad
 \Omega=\{x:G(x,t)<0\}.
\]
This domain has interior, the spatial Hessian is at least $I$, and $s=\|\nabla_xG\|\le1$ on the boundary because every $\|x-p_i(t)\|\le1$ there. Write $V_\beta=\Vol(\Omega)$. At fixed $t$ choose $U=\nabla\phi$ by the smooth Neumann problem
\[
          \Delta\phi=V_\beta'/V_\beta,\qquad \partial_n\phi=-G_t/s .
\]
Compatibility follows from the first variation $V_\beta'=\int_{\partial\Omega}(-G_t/s)\dd S$. The second variation gives
\begin{equation}\label{eq:ste-second}
 -V_\beta(\log V_\beta)''
     =\int_\Omega \|DU\|^2\dd x+
       \int_{\partial\Omega}\frac{D^2_{x,t}G[(U,1),(U,1)]}{s}\dd S .
\end{equation}
Indeed, transport by $x\mapsto x+\tau U(x)$. The second derivative of the Jacobian at zero is $(\operatorname{div} U)^2-\|DU\|^2$ since $DU$ is symmetric. At transported boundary points the defining function at $t+\tau$ has no constant or linear term. By the implicit function theorem the true boundary is a normal graph over the transported one with signed height $-\tau^2D^2_{x,t}G[(U,1),(U,1)]/(2s)+O(\tau^3)$ uniformly. The $O(\tau)$ change in surface element does not affect the quadratic term. These expansions give~\eqref{eq:ste-second}.

Let $\pi_i$ be the normalized exponential weights and $Q=\nlsum_i\pi_iZ_i$ on the smooth boundary. The Hessian of the logarithmic sum contains a nonnegative variance term. Thus its integrand in \eqref{eq:ste-second} is at least $\nlsum_i\pi_i\|U-Z_i\|^2\ge \|U-Q\|^2$. In the following calculation write $W=x-n$ on the smooth boundary, and $H^\circ=H-\bar H$ for surface centering. Polarizing the trace form against the identity field gives
\[
       \mathcal D[x,U]=-\int_{\partial\Omega} W^\circ\cdot U^\circ\dd S .
\]
Use $\mathcal D[U+c x]\ge0$ for any fixed scalar $c$. Completing the square in $U^\circ$ yields
\begin{align}
 -V_\beta(\log V_\beta)''
 &\ge\int_{\partial\Omega}\Bigl(\|Q^\circ\|^2-
              \tfrac12\|Q^\circ-c W^\circ\|^2\Bigr)\dd S-c^2\mathcal D[x]
                      \notag\\
 &\quad+2\int_{\partial\Omega}
         \|U^\circ-(Q^\circ-c W^\circ)/2\|^2\dd S
           +\Vol_{d-1}(\partial\Omega)\,\|\bar U-\bar Q\|^2 .\label{eq:completed}
\end{align}

\smallskip\noindent\emph{\textbf{Passage to the limit.}} Near $t=0$ choose a common interior ball of radius $r_0>0$ centered at $o$. It persists for large $\beta$, by reducing $r_0$ if necessary, since the error of the smooth maximum is bounded by $(\log N)/\beta$. In radial coordinates about $o$, the boundary points converge and almost every ray meets a unique active sphere. There $\pi_i$ concentrates on the active center, the normals converge, $s\to1$ and $U\cdot n=-G_t/s\to Z_i\cdot n$. The radial surface Jacobians are bounded by the common inner and outer radii. Strong convexity between a boundary point $x$ and $o-r_0n$ gives $s\ge \|x-o+r_0n\|/2\ge r_0$. These facts give dominated convergence for the surface integrals in the first line of \eqref{eq:completed} and for $V_\beta'$ by normal velocity. They also give
\[
     \mathcal D[x]\longrightarrow dV-\int_{\partial K_P}\|x-\bar x\|^2\dd S
                 =V(m-b)
\]
at $t=0$, with the analogous formula for $P(t)$.

Divide \eqref{eq:completed} by $V_\beta$ and test against nonnegative smooth functions of $t$. The left side converges distributionally by convergence of $\log V_\beta$. The first line converges by the preceding bounds. For $c=0$ one may retain a lower bound for the second line by projecting onto $n$ in the square, then minimizing over $a=\bar U-\bar Q$. More explicitly the lower bound before division by $V_\beta$ is
\[
 \min_{a\in\reals^d}\Bigl\{\Vol_{d-1}(\partial\Omega)\,\|a\|^2+
 2\int_{\partial\Omega}\Bigl(-G_t/s-Q\cdot n+
                  (Q^\circ/2-a)\cdot n\Bigr)^2\dd S\Bigr\}.
\]
It involves only the prescribed normal derivative. The choice $a=0$ bounds the minimum uniformly. In the limit at $t=0$ this lower bound becomes
\[
 E(Z)=\min_{a\in\reals^d}\Bigl\{ S\|a\|^2+
      \frac12\nlsum_i\int_{F_i}\big((Z_i-\bar Z-2a)\cdot n_i\big)^2\dd S\Bigr\}.
\]
Indeed the coefficients of these quadratics converge and the positive first term keeps minimizers bounded. This expression varies continuously with the configuration, by nullity of ties. By Lemma~\ref{lem:boost-smooth} the distributional bounds hold pointwise. We obtain \eqref{eq:trace} with the additional term $E(Z)$ on the right. The term $E(Z)$ vanishes only if $a=0$ and $Z_i=\bar Z$ on every positive patch, since an open subset of the sphere spans $\reals^d$.

For $Z=P$ retain only the first line of \eqref{eq:completed}. At zero its limit divided by $V$ is
\[
        b-\tfrac12(1-c)^2 b-c^2(m-b).
\]
Its maximum at $c=b/(2m-b)$ is $mb/(2m-b)$. Since $G_P'(1)=-mV$, this value proves~\eqref{eq:ste-strengthened}.
\end{proof}

\subsection{Slopes and radial lengths}\label{sec:slopes}
To compare the two curvatures we need the slopes and the volumes of both configurations in terms of the same few parameters. From here on, slopes and curvatures always refer to scaling all centers about a common origin, which can be chosen independently for each configuration.

\begin{lemma}\label{lem:slope}
Let $L=-\log h_P(1)$ be finite, $m=A_P/V(P)$ and $T=d\rho_P^2/2$. Then, with $\rho=\rho_P$,
\begin{equation}\label{eq:coupled-slope}
   T\le L,\qquad L\le m\le (L+T)/(1-\rho).
\end{equation}
For $2\rho<1$, the centered second moment $b$ of Section~\ref{sec:ste} satisfies
\begin{equation}\label{eq:ste-variance}
                 m-b/2\le L/(1-2\rho).
\end{equation}
\end{lemma}
\begin{proof}
The first two inequalities follow from \eqref{eq:enclose} and log concavity with $h_P(0)=1$. We recall the radial argument from Appendix~\ref{sec:tail-asym} in a form that also handles the change of origin needed for \eqref{eq:ste-variance}. Center first at the circumcenter. Write $D$ for the radial length in a uniform direction. Let $\E_0$ denote expectation with density $D^d/\E D^d$ relative to this uniform law. With $f$ as in Lemma~\ref{lem:ridge-lower}, the surface element is $D^d\dd\sigma/(1-f)$, since $1-f$ is the scalar product of the boundary point with its outer normal. Hence
\[
 m=d\E_0\frac{f}{1-f},\qquad
 f=\frac{1-D^2+\|p_i\|^2}{2}\le-\log D+\rho^2/2 .
\]
Use $f\le\rho$ and $-d\E_0\log D\le L$, the latter by convexity of $t\log t$. These two bounds prove~\eqref{eq:coupled-slope}.

Now center at $\bar p$ as in Section~\ref{sec:ste}. About the new origin the norms of the centers are at most $2\rho$, and $1-2\rho\le D\le1$ because $\bar p$ is in the convex hull of the centers. Use the same notation $D,f,\E_0$ about the new origin. Subtracting the site norm term gives
\[
 m-b/2=d\E_0\frac{1-D^2}{2(1-f)}
        \le \frac{d}{1-2\rho}\E_0[-\log D]
        \le \frac{L}{1-2\rho},
\]
as asserted.
\end{proof}

\subsection{Two choices of origin for radial lengths}

\begin{lemma}\label{lem:entropy-cap}
Let a sequence of lists in growing dimensions satisfy $h_P(1)\to v>0$, $A_P/V(P)\to m$, and let $b,\delta$ now denote the limits of the centered moment of Theorem~\ref{thm:trace} and $d\|\bar p-c_P\|^2$, respectively, where $c_P$ is the circumcenter. Write $\varphi$ and $Q$ for the standard normal density and upper tail. Then
\begin{equation}\label{eq:entropy-simple}
     v\le\min\{2Q(\sqrt{b+\delta}),e^{-m+b/2}\}.
\end{equation}
For $t\ge0$ put
\[
  D_j(a,t)=(1-jQ(t))e^{-a^2/2-at}
      +j(1-a^2-at)Q(a+t)+ja\varphi(a+t).
\]
For each of the following choices we have
\begin{equation}\label{eq:entropy-cap}
  v(1+m-B/2-a^2/2-at)\le D_j(a,t),
 \qquad
 \begin{cases}
  j=2,\ B=b+\delta,\ a=\sqrt{b+\delta},\\
  j=1,\ B=b,\ 0\le a\le\sqrt{b+2\delta}.
 \end{cases}
\end{equation}
For fixed $t\ge0$ both $D_j(a,t)$ are positive and nonincreasing in $a\ge0$.
\end{lemma}
\begin{proof}
Use coordinates about $c_P$ for $j=2$ and about $\bar p$ for $j=1$. Both origins are in the convex hull of the centers. Write $p_i$ in the chosen coordinates, and let $Z=-d\log D\ge0$ with $D$ the radial length in a uniform direction. We have $\rho_P=O(d^{-1/2})$ by \eqref{eq:coupled-slope}, so the origin is interior for all large $d$. Since $S_P/(dV(P))\to1$, the moment $\nlsum_i S_i\|p_i\|^2/V(P)$ tends to $B$ by the parallel axis identity. The proof of \eqref{eq:ste-variance} gives
\[
  \E e^{-Z}=h_P(1),\qquad
  \liminf \E[Ze^{-Z}]\ge v(m-B/2).
\]
It also gives the exponential bound in \eqref{eq:entropy-simple}.

For a standard normal random variable $N$ put $M_1=N$, $M_2=|N|$. For each fixed $q\ge0$ we claim
\begin{equation}\label{eq:radial-dominance}
     \limsup\Pr(Z\le q)\le\Pr(\zeta_j\le q),\qquad
     \zeta_j=a^2/2+aM_j.
\end{equation}
The case $a=0$ is immediate. Write $a_i=\sqrt d\,p_i$ and $R=\sqrt d\,\rho_P$. These are uniformly bounded, with $R^2\ge b+\delta-o(1)$ by the moment about the circumcenter. Use direction $g/\|g\|$ for a standard Gaussian vector $g$. On $\{Z\le q\}$ the point $z g/\|g\|$ with $z=e^{-q/d}$ lies in $K_P$. The ball constraints at this point imply
\[
 -g\cdot a_i\le \frac{\|g\|}{\sqrt d}
      \frac{d(1-z^2)-\|a_i\|^2}{2z}
       \le q-\|a_i\|^2/2+o(1)
\]
outside an event of probability tending to zero. Indeed, restrict to $\big|\|g\|/\sqrt d-1\big|\le d^{-1/4}$, so the error is deterministic and uniform in the sites.

For $j=1$ some $\|a_i\|^2\ge b+2\delta-o(1)$, by averaging over the weights that attain~\eqref{eq:rad}. Apply the corresponding single constraint, since $q/x-x/2$ decreases for $x>0$. For $j=2$ use all the centers at distance $\rho_P$ from the circumcenter. Their unit directions $u_i=-a_i/R$ have zero in their convex hull, so $\max_i g\cdot u_i$ stochastically dominates $|N|$. To see this, partition the sphere into regions where a given $u_i$ maximizes the scalar product, ignoring ties and repeated centers. Each region lies in the hemisphere of $u_i$. On every meridian starting at $u_i$ the region occupies an initial segment of the hemisphere, by its defining homogeneous linear inequalities. For any azimuth the polar angle thus has the hemisphere law with density proportional to $\sin^{d-2}\theta$ truncated from above. Its cosine stochastically dominates the hemisphere cosine. Average in azimuth and over regions and multiply by the independent Gaussian radius. This averaging proves the claimed dominance and hence \eqref{eq:radial-dominance} for $j=2$ as well. Integrating the latter against $e^{-q}\dd q$ on $[0,\infty)$ gives $v\le\E e^{-\zeta_2}=2Q(a)$.

Finally set $\tau=a^2/2+at$. For every real $x$,
\[
 (1+x-\tau)e^{-x}\le
 \int_\tau^\infty(q-\tau)e^{-q}\mathbf1_{\{x\le q\}}\dd q
   =(1+(x-\tau)_+)e^{-\max(x,\tau)}.
\]
Use $x=Z$, take expectations, and apply \eqref{eq:radial-dominance} with dominated reverse Fatou to the integral. The resulting bound is
\[
 v(1+m-B/2-\tau)\le
 \E[(1+a(M_j-t)_+)e^{-a^2/2-a\max(M_j,t)}]=D_j(a,t).
\]
The equality follows by splitting at $t$ and completing the square. The integrand is positive and nonincreasing in $a$, as is seen by differentiation.
\end{proof}

\begin{remark}
For two sites at $\pm a e_1/\sqrt d$ one has $\delta=0$, $b=a^2$, and $Z$ converges in law to $\zeta_2$ by the two ball constraints. Here $v=2Q(a)$ and $m=a\varphi(a)/Q(a)$ by slicing the lens. Both the Gaussian bound in \eqref{eq:entropy-simple} and \eqref{eq:entropy-cap} for $j=2$, $t=0$ are equalities.
\end{remark}

\subsection{The comparison of curvatures}
\begin{proof}[\textbf{Proof of Theorem~\ref{thm:main}}]
We give uniformity details since the lift can use one extra coordinate.

\smallskip\noindent\emph{\textbf{Uniform estimates.}} For $z>0$ with $h_P(z)>0$, apply the bounds to $zP$. Since $h_{zP}''(1)=z^2h_P''(z)$, we may use $m=-z h'_P(z)/h_P(z)$ and $L=-\log h_P(z)$. By \eqref{eq:enclose}, $1/(1-\rho_{zP})\le2e^{2L/d}$. Therefore
\begin{equation}\label{eq:coupled-upper}
 0\le z^2 h_P''(z)\le m^2 h_P(z)\le16 L^2e^{-(1-4/d)L}.
\end{equation}
The right side stays bounded for $d\ge8$ and tends to zero whenever $d\to\infty$ and $h_P(z)\to0$. Consequently $h'_P$ is locally Lipschitz uniformly on compact subintervals of $(0,\infty)$ for $d\ge8$, including across extinction by \eqref{eq:enclose} and convexity. Integrating the uniform bound in \eqref{eq:coupled-upper} twice, as in Proposition~\ref{prop:finite}, gives $D_{d,N}=O(\alpha)$ without the lens theorem.

\smallskip\noindent\emph{\textbf{Comparing at a maximum.}} It suffices to consider pairs with positive loss. Rescale both configurations so that $D_*(z)=h_X(z)-h_Y(z)$ has its positive maximum at one. Such a rescaling is possible since $D_*(0)=0$ and $D_*\le0$ beyond the scale of extinction of $X$. Both volumes are positive at one by \eqref{eq:rad}, and $D_*'(1)=0$. Thus $D_*(1)=O(\alpha)$. For any sequence in growing dimension, pass to a subsequence so that the two volumes at one have common limit $v$. The profiles and their first derivatives have uniform Lipschitz bounds on $[1/2,2]$ by the slope bound and \eqref{eq:coupled-upper}. Hence throughout $|z-1|\le d^{-1/4}$ the volumes are $v+o(1)$ and the two slopes differ by $o(1)$.

We claim on this interval, almost everywhere,
\begin{equation}\label{eq:coupled-second}
                    -D_*''(z)\le 4C+o(1).
\end{equation}
For $v=0$ use the vanishing bound following \eqref{eq:coupled-upper}. For $v>0$ take any sequence of regular scales in the interval and a further subsequence on which $m$ for each configuration tends to the same limit $m_0$, and $T$ for $zX$ tends to $T_0$. Put $L_0=-\log v$. By \eqref{eq:coupled-slope}, $T_0\le L_0\le m_0\le L_0+T_0$. If $L_0=0$ the right side in \eqref{eq:coupled-upper} tends to zero. Suppose $L_0>0$. Pass to a further subsequence with limits $b,\delta$ as in Lemma~\ref{lem:entropy-cap} for the target $zY$. These are bounded by \eqref{eq:coupled-slope} and Theorem~\ref{thm:trace}. Omit subscripts on $m,L,T$ from now on. Theorem~\ref{thm:trace} gives
\[
  0\le b\le m,\qquad
  \limsup h_Y''(z)\le v\Bigl(m^2-\frac{mb}{2m-b}\Bigr).
\]
At the source, dividing \eqref{eq:ridge-lower} by $V$ and using $S/V=d+A/V$ gives the first of two lower bounds,
\begin{equation}\label{eq:source-pair}
 \liminf h_X''(z)\ge v\max\Bigl\{
     \frac{m^2+2(m-1)T}{3},\quad m^2-2T(1+m/3)\Bigr\}.
\end{equation}
For the second, the divergence identity for $t_i\nabla f_i$ from the proof of Lemma~\ref{lem:profile-c} at the circumcenter of $zX$ gives
\[
 3\int_*u^2\le\int_*(\bar t+2u^2)\le\rho_{zX}^2\big((d-1)A+X_2\big).
\]
Insert this bound in \eqref{eq:rel-second}, apply Cauchy--Schwarz to $A_2$ and use $I\le\rho_{zX}^2 S$. Upon division by $V$ and passage to the limit, $\rho_{zX}^2 X_2/V\to0$ by \eqref{eq:coupled-upper}, proving \eqref{eq:source-pair}.

\smallskip\noindent\emph{\textbf{The scalar optimization.}} For $m\le1$, with $T\le L$ in the first entry and $b\ge2(m-L)$ by \eqref{eq:entropy-simple},
\[
 \limsup -D_*''(z)/4
   \le \frac{e^{-L}}6\Bigl[L+m(m-L)\Bigl(1-\frac3{2L}\Bigr)\Bigr]
   \le 1/(6e).
\]
For $m\ge1$ the maximum in \eqref{eq:source-pair} is least at $2T=m^2/(m+1)$, where the entries agree, so
\[
    \limsup -D_*''(z)\le vF(m,b),\qquad
    F(m,b)=\frac{m^2(m+3)}{3(m+1)}-\frac{mb}{2m-b}.
\]
For $m\ge12$ the right side is at most $m^2e^{-m/2}\le144e^{-6}<4C$, since $b\le m$. We give the remaining short numerical certificate explicitly, in rational arithmetic.

Put $c=7/50$. If $\delta\le c$ take $j=2$, $a=\sqrt{b+\delta}$, $s=0$. Otherwise take $j=1$, $a=\sqrt{b+2c}$, $s=c$. In both cases
\[
 (a^2-c-s)_+\le b\le a^2-2s,\qquad
  b+\delta\ge (a^2-s)_+ .
\]
By Lemma~\ref{lem:entropy-cap},
\[
   v\le\min\{2Q(\sqrt{(a^2-s)_+}),e^{-m+a^2/2-s}\},
   \quad v(1+m+s-a^2-at)\le D_j(a,t).
\]
For each $j$ start with $1\le m\le12$, $0\le a\le18/5$, since $a^2\le12+2c$. For a rectangle $[p,P]\times[r,R]$ discard it if $r^2>P+c+s$ or $R^2<2s$. Otherwise $F$ increases with $m$ and decreases with $b$, so set $H=F(P,(r^2-c-s)_+)$. Discard if $H\le0$. With $U=4C/H$, it suffices to check at least one of
\begin{align*}
 2Q(\sqrt{(r^2-s)_+})&\le U,\qquad
 e^{-(p-R^2/2+s)_+}\le U,\\
 D_j(r,t)&\le U(1+p+s-R^2-Rt)
          \quad\text{for some }t=0,0.1,\dots,1.5 .
\end{align*}
These imply $vH\le4C$ by monotonicity of $D_j$. If none is certified, bisect the first interval when $P-p>3(R-r)$ and the second otherwise. The bisection terminates at depth at most $24$, with $11\,268$ and $21\,656$ terminal rectangles for $j=1,2$.

The computation bounds $Q(x)$ by integrating the degree $63,64$ Taylor bounds for $e^{-y}$ at $y=u^2/2$ over $0\le u\le x$. It bounds $e^{-x}$ for $x\ge0$ by the degree $18$ Taylor upper bound at $x/16$ followed by four squarings. The normalizing constant is enclosed using Machin's identity. All rounding is outward. The computation proves~\eqref{eq:coupled-second} uniformly on the stated interval, since any violating sequence would survive the subsequence argument.

\smallskip\noindent\emph{\textbf{Averaging over the scale.}} Let $W$ be the inverse square root of the beta variable with parameters $d/2+1,k/2$, so $Z=W/\E W$. Write $U=W^2/\E W^2$. For $d>6$ and integers $0\le j\le4$, the moments of the beta law give
\[
 \E U^j=\nlprod_{i=0}^{j-1}
       \Bigl(1+\frac{2ik}{(d-2i)(d+k)}\Bigr)
       =1+j(j-1)\alpha+O(\alpha/d).
\]
The error is uniform since $\alpha\le1/d$. Thus $\E(U-1)^2=2\alpha+O(\alpha/d)$ and $\E(U-1)^4=O(\alpha/d)$. By the identity
\[
       \sqrt U-1-\frac{U-1}{2}=-\frac{(\sqrt U-1)^2}{2}
\]
the linearization has $L^2$ error $o(\sqrt\alpha)$ and $\E\sqrt U=1+O(\alpha)$. Since $Z=\sqrt U/\E\sqrt U$, it follows that
\[
  \operatorname{Var}Z=\alpha/2+o(\alpha),\qquad
  \E(Z-1)^4=O(\alpha/d).
\]
In particular the second moment about one outside $|Z-1|\le d^{-1/4}$ is $o(\alpha)$. Also $Z\ge1/\sqrt2$ by $\E W^2=1+k/d$. The bound \eqref{eq:coupled-upper} controls the second derivative on this entire half-line. Integrate \eqref{eq:coupled-second} twice on the central interval and use the uniform bound outside it. Since $D_*'(1)=0$ and $\E D_*(Z)\le0$, these bounds give
\[
      D_*(1)\le\E[D_*(1)-D_*(Z)]
      \le (2C+o(1))\operatorname{Var} Z+o(\alpha)
      =(C+o(1))\alpha .
\]
The argument applies to every sequence after subselection, proving uniformity.

\end{proof}

\end{document}